\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scale=.91]{tgheros}
\usepackage[margin=27mm,top=28mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr}
\makeatletter
\renewcommand*\l@section{\vskip3.5pt\@dottedtocline{1}{0em}{2em}}
\makeatother
\usepackage{titlesec}
\definecolor{ink}{HTML}{163952}
\definecolor{sea}{HTML}{006C70}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,
 bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{intersectiontext}{22C2}
\pdfglyphtounicode{intersectiondisplay}{22C2}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{circlemultiplytext}{2A02}
\pdfglyphtounicode{circlemultiplydisplay}{2A02}
\pdfglyphtounicode{circleplustext}{2A01}
\pdfglyphtounicode{circleplusdisplay}{2A01}
\newcommand{\papertitle}{Zero-error list decoding and quantum exclusion}
\newcommand{\names}{Mark Gladden - Astra 6.3}
\newcommand{\keywords}{zero-error capacity, list decoding, classical-quantum channels, state exclusion, antidistinguishability, adaptive channel discrimination, error exponents}
\hypersetup{pdftitle={\papertitle},pdfauthor={\names},
 pdfsubject={Quantum information theory, classical-quantum channels and hypothesis exclusion},
 pdfkeywords={\keywords}}
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\thesection}{.6em}{}
\titleformat{\subsection}{\large\sffamily\bfseries\color{ink}}{\thesubsection}{.6em}{}
\titleformat{\subsubsection}{\normalsize\sffamily\bfseries\color{ink}}{\thesubsubsection}{.6em}{}
\setlist{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=*}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}

\newcommand{\D}{\mathcal D}
\newcommand{\X}{\mathcal X}
\newcommand{\M}{\mathcal M}
\newcommand{\E}{\mathbb E}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ii}{\mathrm i}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\ray}[1]{\lvert #1\rangle\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Hom}{Hom}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{\papertitle}{start}
\begin{center}
{\color{sea}\rule{\linewidth}{1.1pt}}\par\vspace{9pt}
{\sffamily\bfseries\color{ink}\LARGE \papertitle\par}
\vspace{13pt}
{\large \names\par}
\vspace{3pt}
{\normalsize EQP.ai research laboratory\par}
\vspace{8pt}
{\color{sea}\rule{\linewidth}{.35pt}}
\end{center}

\begin{abstract}
For a finite classical-quantum channel, we characterize positive zero-error capacity with a fixed list of at most L messages, without assistance or feedback. Split L+1 positions into two nonempty groups. For each split there must be an assignment of input letters that makes the two intersections of output supports orthogonal. Assignments may differ between splits. We prove sufficiency for mixed outputs by converting a signed decomposition of the identity into one exact measurement on finitely many copies. Independent products take the union of the passing split sizes. Activation starts at L = 3, and we determine the sharp number of indispensable factors. For causal exclusion of one fixed unknown memoryless channel, Kraus spans and successive input restrictions distinguish exponential decay, doubly exponential decay and finite certainty when the channels are not all identical. We compute exclusion exponents for readable flags with pure conditional states and for a restricted full-rank class with two internally commuting groups. On an irreducible qutrit triple the collective rate exceeds 2.151 nats per copy, while fresh sublinear blocks with only classical feedback achieve at most 1.960. We give counterexamples to reductions using auxiliary binary tests or joint spectral data. The general mixed-state exponent and its convergence remain open here.
\end{abstract}
\noindent{\small\raggedright\hyphenpenalty=10000
\par}
\smallskip
\noindent{\small\textbf{MSC 2020}\quad 81P45, 81P47, 94A24, 94A40.\par}
\begingroup
\small
\tableofcontents
\endgroup
\clearpage
\section{What a short list requires}\label{intro}

Suppose that four messages compete for three places on a list. A receiver
only has to name one message that was not sent. Now suppose a vector $v$
lies in the output supports of messages 1 and 2, and a vector $w$ in
those of 3 and 4. Each effect of a perfect measurement must annihilate
at least one of the two vectors. Inserting all the effects into their
inner product gives $\ip vw=0$. A nonzero inner product would survive
every finite repetition of the experiment.

There is a second kind of test, with one message on one side and three
on the other. Neither size can be dropped. In a code of product words
the receiver can use different positions to supply the orthogonality
for different splits. One of the main issues is whether such
orthogonalities, taken separately, can be realized by \emph{one}
positive measurement after finitely many repetitions. We prove that
they can.

\subsection{The coding statement}

Let $W$ send a letter $x$ in a finite nonempty alphabet $\X$ to a
density matrix $W(x)$ with support $S_x$ on $\HH$. A word of length
$n$ gives the tensor product of its outputs in order. There is no
feedback, assistance or quantum encoding. A code of $M$ distinct words
uses a single positive operator-valued measure (POVM) with outcomes
subsets of $[M]=\{1,\ldots,M\}$ of size at most $L$. Under each message
the outcome must contain it with probability one. Write $M_n$ for
the maximum size and use natural logarithms unless bits are indicated.
In the convention of Dalai, Girardi and Lami \cite[Sec.~I.A]{DGL},
\[
 C_{0,L}(W)=\limsup_{n\to\infty}\frac1n\log\frac{M_n}{L},
 \qquad L\ge1\ \text{a fixed integer}.
\]
Allowing repeated words changes $M_n$ by at most a factor $L$. All
indices using the same word must fit on any list of positive probability
for that word, and one can keep one representative per word.

\begin{theorem}[Fixed lists]\label{coding}
Put $r=L+1$ and $s=\lfloor r/2\rfloor$. Say that $W$ passes size $a$
if there are $x_1,\ldots,x_r\in\X$, repetitions allowed, such that
\begin{equation}\label{size}
 \bigcap_{j=1}^{a} S_{x_j}\ \perp\
 \bigcap_{j=a+1}^{r} S_{x_j}.
\end{equation}
An empty family of constraints gives $\HH$. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $C_{0,L}(W)>0$.
\item Some finite code has more than $L$ messages.
\item For every $a=0,\ldots,s$ the channel passes size $a$.
\end{enumerate}
The tuple may depend on $a$. For independent products with Cartesian
input alphabets the passing sizes form the union of the individual sets.
In a positive product at most $s$ factors can be indispensable, and
this bound is sharp.
\end{theorem}

Here and below a proper split has two nonempty sides. A proper pass
implies the size-zero pass with the same tuple, since the intersection
of orthogonal spaces is zero. Thus the test for a list of three amounts
to two searches on quadruples. The example in \sect{product} has one
factor passing only sizes $0,1$ and a second passing only $0,2$.
For small overlap its shortest inner code uses four product letters. Theorem~\ref{coding}
is proved in \sect{product} after the state argument in \sect{states}.

\subsection{Context and scope}

The mixed-output positivity question occurs in the April revision of
\cite[Sec.~I.B]{DGL}, which gives a general converse and proves
positivity for nonconstant pure outputs at $L\ge2$. Numbered
literature citations refer to the linked preprint versions.
The fixed-list problem differs from transmission with vanishing error and an
exponentially increasing allowance \cite{Hayashi}. It also differs from
the assisted communication problem of Duan, Severini and Winter
\cite[Thm.~6(iii),(vi)]{DSW}. Their empty-intersection condition
allows exclusion among words of a suitable type. Here the receiver
must keep at most $L$ candidates even as the code grows.
We give a separate observation for growing subexponential lists below.

State exclusion has roots in compatibility of state assignments
\cite{CFS}. Bandyopadhyay et al.\ \cite{BJOP} formulate exclusion,
including exclusion of subsets, by semidefinite programming. Pure-state
Gram criteria and classification are developed in
\cite{JRS,JLRS,JLRS2,Kron}. Three distinct pure states suffice for
eventual single exclusion \cite[Prop.~44]{JMMW} when unused answers
are permitted. For copy bounds see \cite[Cor.~18]{JLRS2}.
Roy et al.\ \cite[Def.~1, Thm.~7]{Roy} study activation under an
additional occurrence requirement, addressed in Proposition~\ref{occur}.
For mixed states pairwise support intersections can persist under
every tensor power. Our state proof resolves the identity by Hermitian
matrices on individual complements, then uses fresh blocks to make
the resolution positive without losing exact normalization.

For a channel one may keep a quantum memory between calls. In
\sect{causal} the split test becomes a test on products of Kraus
operators, and an input restriction procedure determines the possible
speeds of decay. With at least two distinct devices, single exclusion
can have ordinary exponential decay, doubly exponential decay with
an integer base, or finite certainty. Duan, Feng and Ying \cite{DFY} and Vence-Nogueira
\cite{VN} supply the binary precedents. We prove the finite-family
result including the case in which every pair shares a branch. The
construction has to finish the experiment with only one copy of its
current memory.

Mishra, Nussbaum and Wilde \cite{MNW} and Ji et al.\ \cite{JMMW}
study exclusion exponents and give classical solutions and quantum
bounds. We distinguish lower and upper exponents throughout.
Section~\ref{flags} gives the limit for general finite decisions when
a readable classical flag leaves a pure conditional state. For
full-rank single exclusion \sect{spectral} gives a different formula
under a spectral inequality. The question there is how to assign
each overlap between two eigenvectors to an outcome with small cost.
Section~\ref{records} compares the resulting collective test with the
best classical records from measurements on fresh blocks. For an
explicit triple of full-rank qutrits the collective exponent exceeds
$2.151$ nats per specimen while the record exponent is at most $1.960$.
Sections~\ref{centers}--\ref{threshold} test ways of simplifying the
general problem. In particular the order in which block length and
repetition count grow will matter.

All spaces are complex and finite dimensional. Input and output spaces
have positive dimension. All label, flag and answer sets are finite and
nonempty. Exact linear-algebra tests assume exact equality and rank
information, for example algebraic matrix entries with exact arithmetic.
No robustness to changes of support or efficient implementation is
implicit.

\section{Excluding a fixed preparation}\label{states}

\subsection{Decisions and conflicts}

The label $i$ is drawn once with fixed prior $\pi_i>0$. Under $i$ the
receiver gets $\rho_i^{\otimes n}$. For a finite answer set $\D$ let
$B_d$ consist of the labels on which answer $d$ is wrong. Effects
$M_d\ge0$ sum to $I$, zero effects are permitted and there is no
inconclusive answer. Write
\[
 P_n=\inf_M\sum_i\pi_i\sum_{d:\,i\in B_d}\Pr_i(d),\qquad
 E_-=\liminf_n\frac{-\log P_n}{n},\quad
 E_+=\limsup_n\frac{-\log P_n}{n}.
\]
We take $-\log 0=+\infty$. Fixed positive finite prices on wrong
pairs change the risk by at most constant factors. In single exclusion
the outcome is a label and is wrong exactly when it equals the truth.
On a nonempty label set $C$ we usually use the sum error
\[
 p_n(C)=\inf_M\sum_{i\in C}\Pr_i(i),\qquad
 p_0(C)=1,\qquad 0\le p_n(C)\le1 .
\]
For single exclusion on the whole family we omit $C$. Then
$\pi_{\min}p_n\le P_n\le\pi_{\max}p_n$, so the two exponents can
equally be computed from $p_n$.

A \emph{conflict} meets every $B_d$. This is the transversal
description of incompatibility in classical Bayesian decisions
\cite[Thm.~2 and preceding discussion]{PL}, here allowing even a
truth with no valid answer. If there is no conflict some answer is universally correct.
A label with no valid answer creates a singleton conflict. For the
inclusion-minimal conflicts $C_1,\ldots,C_q$, $q\ge1$, we have
\begin{equation}\label{conflicts}
 \pi_{\min}\max_j p_n(C_j)\ \le\ P_n\
 \le\sum_{j=1}^q p_{\lfloor n/q\rfloor}(C_j).
\end{equation}
Indeed map answer $d$ to a fixed element of $C_j\cap B_d$. The new
error at any truth in $C_j$ is charged to an original error there.
Conversely, test the conflicts on separate fresh blocks and delete
each returned label. The survivors contain no conflict and admit a
common valid answer. Choose arbitrarily if the set is empty. A mistake
requires deletion of the true label by a test containing it. A union
bound proves \eqref{conflicts}, with arbitrarily close approximations
to the infima if needed. This argument applies unchanged to the
memoryless devices below. It can lose constants in rates.

\subsection{The support test}

Let $S_i=\ran\rho_i$ and $S_A=\bigcap_{i\in A}S_i$, with
$S_\varnothing=\HH$. Write $\Pi_S$ for orthogonal projection on $S$.

\begin{theorem}[Eventual exclusion]\label{state}
A finite perfect decision exists if and only if for every minimal
conflict $C$ and every split, including empty sides,
\begin{equation}\label{cut}
                  S_A\perp S_B,\qquad A\sqcup B=C .
\end{equation}
This is also equivalent to $E_-=+\infty$ and to $E_+=+\infty$.
\end{theorem}

\begin{proof}
If a split fails, take unit $v\in S_A,w\in S_B$ with $z=\ip vw\ne0$.
In the overlap of their $n$th powers insert $\sum_d M_d=I$. For
each $d$ choose $i(d)\in C\cap B_d$ and charge the vector on the
side containing $i(d)$. The norm of $\sqrt{M_d}$ on the other unit
vector is at most one. If $\lambda$ is the smallest positive
eigenvalue among the states, the squared norm on the charged vector
times $\lambda^n$ is at most $\Tr M_d\rho_{i(d)}^{\otimes n}$, by
positive order. Cauchy--Schwarz over the answers gives
\begin{equation}\label{charged}
                  P_n\ge \pi_{\min}\lambda^n|z|^{2n}/|\D|.
\end{equation}
The same argument proves a useful variant. If on one side each state dominates
$c\,vv^*$ and on the other each dominates $c\,ww^*$, the sum error
of single exclusion on $C$ is at least $c^n|z|^{2n}/|C|$.
The argument applies directly to block states and block-dependent
directions, with the domination weight for the entire block. For
example, if the dominations on a block are $c_i$ and its two unit
directions are $v,w$, the sum error on that block is at least
$(\min_i c_i)|\ip vw|^2/|C|$.

For sufficiency it is enough by \eqref{conflicts} to work on one
conflict $C$ of size $r$. For a split put $\Pi_A=\Pi_{S_A}$.
Whenever $\Pi_AT\Pi_B=0$ we have
\begin{equation}\label{split}
          T=(I-\Pi_A)T+\Pi_AT(I-\Pi_B).
\end{equation}
The first term is a sum of matrices whose ranges lie in individual
$S_i^\perp$ for $i\in A$. Indeed $S_A^\perp=\sum_{i\in A}S_i^\perp$,
and a linear right inverse of the addition map onto this sum gives
the decomposition of each column. The second term decomposes in
the same way on the adjoint side for $i\in B$.

In one slot per \emph{ordered} split use \eqref{split} with $T=I$,
as allowed by \eqref{cut}. Tensor these $k=2^r$ identities and expand.
Record each label used on the range side as a left mark and each
used on the adjoint side as a right mark. If the two sets were
disjoint, a split placing all right marks in $A$ and all left marks
in $B$ could not have supplied a factor of this term. Thus some
label is marked on both sides. Assign the term to one such label
and take Hermitian parts after summing. On a block of $k$ copies,
\[
 I=\sum_{i\in C}X_i,\qquad X_i=X_i^*=Q_iX_iQ_i,\qquad
 Q_i=I-\Pi_{S_i^{\otimes k}} .
\]
The $X_i$ may be indefinite. The marks ensure their two support
constraints even when different slots supplied the marks.

\emph{From signed operators to a POVM.}
Set $T_i=tQ_i$ with $0<t<1/r$ and $F_b=I-\sum_iT_i$.
Then $F_b\ge0$ and $\norm{F_b}<1$, since a common kernel vector of
all $Q_i$ would be killed by the identity. Choose $N\ge1$ with
$\max_i\norm{X_i-T_i}\norm{F_b}^N<t$. On $N+1$ blocks set
\begin{equation}\label{telescope}
 M_i=\sum_{j=0}^N F_b^{\otimes j}\otimes T_i\otimes I^{\otimes(N-j)}
       +(X_i-T_i)\otimes F_b^{\otimes N}.
\end{equation}
Summed over $i$ the first parts telescope to $I-F_b^{\otimes(N+1)}$.
The corrections sum to the exact deficit. Each correction is supported
on the \emph{first} block's $Q_i$ and has norm less than $t$, so the
$j=0$ term absorbs its entire negative part. All other terms of the
sum are positive. Each term annihilates the true support at $i$.
This proves finite perfection. Ignoring further copies gives both
infinite exponents.
Together with \eqref{charged} it proves all equivalences.
\end{proof}

For excluding exactly $m$ of $q$ labels, $1\le m\le q$, the minimal
conflicts are all $(q-m+1)$-sets, since their complements cannot contain
an $m$-set. Excluding none is free, excluding all always fails, and
excluding $q-1$ for $q\ge2$ requires pairwise orthogonality. Equivalently,
the smallest eventual list of surviving labels has allowance
\[
 \max_{\norm v=\norm w=1,\ \ip vw\ne0}
 \big|\{i:v\in S_i\ \text{or}\ w\in S_i\}\big|.
\]
A failed split covers the indicated labels by two such directions.
Conversely assign each covered label to a direction it contains to
obtain a failed split on that set or any nonempty subset. This list
concerns a given family of repeated preparations. The coding problem
allows the sender to design the words.

\begin{example}[Four planes]\label{cycle}
Choose a basis $v_1,\ldots,v_4$ with Gram matrix $G=I+0.6H$, where
$H$ is the real symmetric adjacency matrix of the four-cycle with
successive weights $1,1,1,-1$. Since $H^2=2I$,
$0.15I<G<1.85I$. State $i$ is uniform on the plane spanned by
$v_i,v_{i+1}$, cyclically. Triple intersections vanish and the
nonzero intersections in complementary pair cuts are opposite
orthogonal columns. All splits pass.

On one copy, compress each effect by the basis matrix $V$, so that
the positive pieces must sum to $G$. Piece $i$ must vanish on its
two forbidden indices. Each edge can appear in only one piece, which
requires trace at least $2(0.6)$ by positivity. This would cost $4.8>4$.
Yet twelve copies suffice. On each allowed edge take the signed piece
with diagonal entries $0.5$ and the required off-diagonal, and a
reserve equal to $0.075$ times the identity on that edge. Each vertex lies in two allowed edges, so the signed pieces
sum to $G$ and the reserves sum to $0.15I$. In these coordinates $0\le G-0.15I\le(34/37)G$ and
each signed piece less its reserve is bounded below by $-0.175$
times the edge projection. Use \eqref{telescope} with these pieces
and reserves, with $G$ in place of the identity in the compressed
coordinates. Positivity follows from $0.175(34/37)^{11}<0.075$.
Indeed the correction is bounded below by the negative of
$0.175(34/37)^{11}$ times the edge projection tensored with
$G^{\otimes11}$. Inverse congruence by $V^{\otimes12}$ gives the
physical POVM.

Changing just $G_{13}=G_{31}$ to $0.01$ preserves positivity and all
intersection dimensions. Now the split $\{4,1\}\mid\{2,3\}$ fails.
No number of copies suffices.
\end{example}

\section{From exclusion to codes and products}\label{product}

\subsection{Witnesses in different coordinates}

For any array of subspaces $V_{it}\subseteq\HH_t$,
\begin{equation}\label{productid}
 \bigcap_i\bigotimes_t V_{it}=\bigotimes_t\bigcap_i V_{it}.
\end{equation}
A product subspace is the intersection of the constraints in each
slot, by commuting slot projections. Intersecting constraints within
a slot is done by expanding in a basis of the remaining slots.
Two product spaces are orthogonal exactly when orthogonality holds in
some slot, since otherwise simple tensors give a nonzero inner product.

\begin{proof}[Proof of the equivalences in \thm{coding}]
Positive rate implies (ii). Restrict a code as in (ii) to any $r$
messages. Return one omitted index among these, with deterministic
tie breaking. This is a perfect exclusion measurement on their word
states. By \thm{state} every split passes for the word supports.
Equation~\eqref{productid} gives a witnessing coordinate for each
split and proves (iii).

Conversely allocate a column to each proper split of $[r]$ up to
interchange. In that column permute a witnessing tuple to fit the
two groups. If necessary, append binary columns distinguishing the
rows. At least two different letters exist since a constant channel
fails \eqref{size}. Extra columns preserve all witnesses. The word
states satisfy \eqref{cut}. A finite number of repetitions gives by
\thm{state} an inner code of length $b_0$ which always excludes one
of its $r$ messages.

To obtain rate without multiplying the list sizes we use classical
perfect hashing. We include the probabilistic deletion argument
for the baseline bound, which can be improved in a number of
alphabets \cite{XY}. Draw $M=\lfloor e^{mR}\rfloor$ independent
uniform words of length $m$ over the $r$ inner symbols. A given
$r$-set of indices fails to display every symbol together in any
coordinate with probability $(1-r!/r^r)^m$. If
$0<R<-\log(1-r!/r^r)/(r-1)$ the expected number of failing sets is
at most $M^r(1-r!/r^r)^m=o(M)$. In a realization with at most that
many, delete one index per failing set, ignoring sets already broken.
Once at least $r$ indices survive, no two remaining words coincide.

Measure the inner blocks and keep the outer rows consistent with all
lists. Any $r$ surviving candidates would display every symbol in
one coordinate where one symbol has been excluded. Thus at most
$r-1$ survive, always including the transmitted row. Padding unused
positions is harmless. Letting $R$ increase proves
\begin{equation}\label{hash}
 C_{0,L}(W)\ge\frac{-\log(1-r!/r^r)}{(r-1)b_0}>0 .
\end{equation}
\end{proof}

For $L=1$ the test asks for an orthogonal pair. For nonconstant
pure outputs and $L\ge2$, put two distinct rays on the larger
side. For commuting outputs the common eigenbasis makes disjoint
coordinate spaces orthogonal. The condition becomes zero intersection
for \emph{some at most $r$ letters}. In dimension $r+1$ the $r+1$
diagonal laws each uniform off their own coordinate have zero
intersection over the alphabet, yet every $r$ letters share a
coordinate.

\lead{Which list limit}
For comparison, let $L_n\to\infty$ with $\log L_n=o(n)$ and use the
same normalized rate with $L_n$ at length $n$. Positivity in this
case is equivalent to $\bigcap_{x\in\X}S_x=0$. Indeed, a common
direction gives a common tensor direction for every word, precluding
$M>L_n$. If $m$ letters have zero intersection, take $r=2m-1$.
The larger side of every split can contain all $m$ letters. Theorem
\ref{coding} supplies a positive rate at the fixed allowance $2m-2$,
and increasing to $L_n$ costs only $o(1)$ in normalized log size.
The limit of capacities as a fixed allowance increases and a list
allowance exponential in block length are separate questions.

\subsection{Activation and its maximal number of factors}

\begin{proof}[Proof of the product assertions in \thm{coding}]
Apply \eqref{productid} to a tuple of product letters. A passing
factor can be completed with arbitrary letters in the others, and
a pass in the product must come from some factor. This proves the
union rule. Select one witness factor per positive size. Those at
most $s$ factors already suffice, as any proper pass gives size zero.
An indispensable factor, whose removal destroys positivity, must
occur in every such selection.

For $r\ge4$ construct channels $W_k$, $1\le k\le s$, with $r$
symbols and output dimension $r$. Partition the indices into groups
of sizes $k$ and $r-k$. Choose unit basis columns $w_j$ with inner
product $\tau\in(0,1)$ within a group for distinct columns and zero
across groups. Each Gram block $(1-\tau)I+\tau\mathbf1\mathbf1^*$
is positive definite. Output $i$ is the uniform state on the span
of all columns except $w_i$.

A tuple missing a symbol has the corresponding column in all its
supports. Otherwise the tuple is a permutation. By uniqueness of
basis coordinates the two intersections are spanned by the
complementary sublists. Orthogonality on a proper split is equivalent
to splitting neither group. The passing sizes are exactly $\{0,k\}$,
also for equal halves. The full product is positive and every proper
nonempty subproduct has zero capacity at this same allowance.
For $r=2,3$ one factor with orthogonal outputs attains the bound of
one. These cases permit no activation of zero capacities.
\end{proof}

At $\tau=0$ every factor in this construction passes all sizes.
Unbounded numbers of indispensable factors require varying $L$
across examples. The product model uses classical words in the
Cartesian alphabet. Superactivation with quantum inputs, as in
\cite{CCH}, has different encoding resources.

\begin{example}[Three places and four messages]\label{schedule}
The factors $W_1,W_2$ pass $\{0,1\}$ and $\{0,2\}$. At
$\tau=1/112$ use the following four product letters per codeword.
Each active entry specifies the split of the four message indices
between the two groups of that factor. Map indices bijectively to its
symbols respecting the indicated split.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
 & Use 1 & Use 2 & Use 3 & Use 4\\
\midrule
$W_1$ & $1\mid234$ & $2\mid134$ & $3\mid124$ & $4\mid123$\\
$W_2$ & $12\mid34$ & $13\mid24$ & $14\mid23$ & ignored\\
\bottomrule
\end{tabular}
\end{center}
Send a fixed symbol in the unused position. In the seven active slots
index each relabelled basis by messages. A row of tensor indices
belongs to the spanning set for message $i$ precisely when it avoids
$i$. Two rows whose index sets are disjoint have zero Gram entry,
since some scheduled split separates the sets. The absolute Gram
row sum, including the diagonal, is at most
$(1+2\tau)^4(1+\tau)^3<2$.
For each unordered pair with entry $z\ne0$, use a positive two-row
matrix with off-diagonal $z,\bar z$ and both diagonal entries
$|z|$. Assign it to an index common to the rows. Assign each
nonnegative diagonal remainder to an index in its row. If $V$ is the
product basis matrix, these pieces $G_i$ sum to $V^*V$ and
$(V^{-1})^*G_iV^{-1}$ give a perfect POVM. Equation~\eqref{hash}
gives $-\log_2(1-24/256)/12>0.01183$ bits per product use.
Four uses are necessary throughout $0<\tau<1$. Each of the four
singleton splits needs a witness in $W_1$, and a permutation column
in $W_1$ witnesses just one of them. A nonpermutation witnesses none.
\end{example}

\begin{corollary}[Shortest inner codes for the activation family]\label{length}
For $r\ge4$ use one copy of each $W_k$ per product use and let
\[
 n_k=\begin{cases}
 \binom rk & 2k<r,\\[2pt]
 \tfrac12\binom rk & 2k=r,
 \end{cases}
 \qquad b=\max_{1\le k\le s} n_k .
\]
Any code with more than $r-1$ messages and list allowance $r-1$
requires at least $b$ product uses. This minimum is attained if
\[
                 \prod_{k=1}^s (1+(r-k-1)\tau)^{n_k}<2 .
\]
In particular this holds for all sufficiently small $\tau>0$ at
each fixed $r$.
\end{corollary}
\begin{proof}
Restrict to $r$ messages. Each of the $n_k$ unordered splits with
smaller side $k$ needs a witnessing factor and position. Only $W_k$
can supply it, and each permutation column supplies just one such
split. This gives the lower bound. Conversely schedule those $n_k$
permutations in distinct positions of factor $k$, independently
across factors, and ignore unused slots. Two
tensor basis columns indexed by strings with disjoint sets of
message indices are orthogonal. Indeed those sets extend to a
scheduled split. The displayed product
bounds the absolute Gram row sum since the larger clique has
$r-k$ columns. The positive pair pieces and inverse congruence of
Example~\ref{schedule} therefore apply verbatim to the $r$ messages.
\end{proof}

\section{Causal exclusion of memoryless devices}\label{causal}

\subsection{Two finite tests}

Now label $i$ specifies a completely positive trace-preserving map
$\Phi_i$ from operators on $X$ to operators on $Y$. The label stays
fixed. Each call is an independent use of that map, without access
to its environment. A tester uses at most $n$ calls in ordinary
causal order with ideal operations, arbitrary finite reference and
quantum memory, and a final POVM. A parallel tester prepares all inputs
before any outputs arrive. We allow the memory and precision to
depend on $n$. Write $p_n$ for the infimum of single-exclusion sum
error on a conflict $C$, with $r=|C|$.

Let $K_i\subseteq\Hom(X,Y)$ be the complex linear span of the Kraus
operators of $\Phi_i$. Under vectorization this is the support of
its Choi matrix, since that matrix is the sum of outer products of
the vectorized Kraus operators. For a nonempty set $A$ write
$K_A=\bigcap_{i\in A}K_i$. A \emph{split obstruction} is a proper
split $A\sqcup B=C$ satisfying
\begin{equation}\label{cross}
 I_X\in V_{A,B}=\Span_{\C}\{U^*V:U\in K_A,\ V\in K_B\}.
\end{equation}
Taking adjoints exchanges the sides. Independently, form
\begin{equation}\label{height}
 H_0=X,\qquad D_j=\bigcap_{i\in C}(K_i|_{H_j}),\qquad
 H_{j+1}=\{x\in H_j:Dx=0\ \text{for all }D\in D_j\}.
\end{equation}
Restrict each span \emph{before} intersecting. The height $h$ is the
first index with $H_h=0$, or $\infty$ at nonzero stabilization.
There are at most $\dim X$ strict drops.

\begin{theorem}[Causal regimes]\label{regime}
If all channels in $C$ coincide, including a singleton, $p_n=1$.
Otherwise the following cases are exhaustive.
\begin{enumerate}[label=(\roman*)]
\item A split obstruction or $h=1$ gives $-\log p_n=\Theta(n)$.
\item Without a split obstruction, $h=\infty$ gives a perfect test
at finite length.
\item Without a split obstruction, $2\le h<\infty$ gives $p_n>0$ at
every finite length and
\[
             -\log p_n=(\ell+o(1))h^n,\qquad 0<\ell<\infty .
\]
The coefficient depends only on the respective Kraus spans. The
minimum number of calls for sum error at most $\delta$ is
$\log\log(1/\delta)/\log h+O(1)$ as $\delta\downarrow0$.
\end{enumerate}
\end{theorem}

For two labels exclusion is binary discrimination with switched
answers. The cross span and restriction procedure for finite
perfection are due to Duan, Feng and Ying \cite[Thm.~1]{DFY}.
We credit the full binary rate classification, height scaling,
layer weights and hypothetical initial information to Vence-Nogueira
\cite[Thm.~1]{VN}, who also obtains an $O(n)$ remainder and a
one-qubit implementation in the doubly exponential regime.
The discontinuity in \cite[Eq.~(2)]{VN} explains why pointwise
positive common mass and compactness alone cannot justify a uniform
floor as in \cite[Lem.~1]{YZ}. References \cite{VR,BLK} address
single-query exclusion and parallel binary discrimination respectively.
The adaptive converse in \cite[Thm.~26]{JMMW} uses comparison
channels. In particular a common Choi support need not accommodate the Choi
matrix of any trace-preserving map.

For more labels any two possible memory supports may intersect.
A deterministic map taking them to two distinct pure hints would have
to send a common vector to both rays. Our proof instead uses a
distance to the intersection of the whole family. We give the full
argument for all $r\ge2$ in the next three subsections.

\subsection{Lower bounds uniform over testers}\label{floor}

Common isometric dilations retain all records coherently until the
final POVM. Pad unused calls with dummy inputs and retain their outputs.
Starting from a pure vector, expand the tester using actual Kraus
operators. For truth $i$ the squared norms of the terminal history
vectors sum to one. After applying the square root of the error effect
for $i$ they sum to its error. Replacing each slot by a member of
$K_i$ therefore bounds the resulting terminal norm by the product
of its Kraus coefficient vector norms, by Cauchy--Schwarz on histories.
With the error effect one gains a factor of the square root of the
error at $i$.

If \eqref{cross} holds write $I=\sum_\alpha U_\alpha^*V_\alpha$,
absorbing coefficients in the operators. Expand the initial unit
self-overlap by inserting this identity at each successive input,
with identities on spectators. Common isometries preserve the
expanded inner products. At the end insert the POVM. Each left
history can be represented at every label on side $A$, each right
history at every label on side $B$. For outcome $i$ charge the side
containing $i$ with the error factor. If $u_\alpha,v_\alpha$ bound
the respective coefficient norms over the two finite sides, total
sum error $e$ satisfies
\[
 1\le r C_0^n\sqrt e,\qquad C_0=\max\{1,\sum_\alpha u_\alpha v_\alpha\}.
\]
For a fixed index string $\alpha_1,\ldots,\alpha_n$ and an outcome
$i\in A$, the summand is bounded by
$\sqrt{\Pr_i(i)}\prod_t u_{\alpha_t}v_{\alpha_t}$. Use the right
history for the error factor if $i\in B$. The intersections let
us select the charged label after expanding the histories.

For finite height we claim that for a family constant $0<c_0\le1$,
\begin{equation}\label{rec}
                        p_{n+1}\ge c_0p_n^h .
\end{equation}
Assume $p_n>0$, starting from $p_0=1$. Given a first pure probe $x$
including its reference, pull the wrong effect for $i$ back through
the remaining $n$ calls made to device $i$, obtaining a positive
contraction $F_i$ on the post-query space. The tester is the same, but the channel in its remaining slots
depends on the truth. In particular the $F_i$ need not be a POVM. They satisfy
$\sum_i F_i\ge p_n I$ because every \emph{common} unit vector there
can be prepared at the start of an $n$-call experiment.

Write $E_j=H_j\ominus H_{j+1}$ for $0\le j<h$. Use projections on
these layers to define $x_{<j},x_{\ge j}$, with reference identities
implicit. For each element $D$ of a fixed basis of $D_j$, choose
lifts $D_i\in K_i$ equal to $D$ on $H_j$. The first-call Kraus
estimate gives $\norm{\sqrt{F_i}D_ix}\le C\sqrt e$. Subtracting
the earlier layers, squaring and summing gives
\[
 \sqrt{p_n}\norm{D x_{\ge j}}\le C'(\sqrt e+\norm{x_{<j}}).
\]
Stack the basis maps. Their common kernel is $H_{j+1}$, and their
least positive singular value is unchanged on tensoring with the
reference identity. This bounds the layer-$j$ component with the
same right side up to a constant and a factor $p_n^{-1/2}$.
Induction, using $p_n\le1$, gives
$\norm{x_{\le j}}\le C''\sqrt e\,p_n^{-(j+1)/2}$.
At $j=h-1$ the left side is one. Taking the infimum proves
\eqref{rec}, including positivity at the next length.

At height one this is an exponential floor. For $2\le h<\infty$
the sequence
\begin{equation}\label{mono}
           \frac{-\log p_n+\log(1/c_0)/(h-1)}{h^n}
\end{equation}
is nonnegative and nonincreasing. It has a finite limit. To prove
strict positivity when every obstruction is absent we first need an
exact way to finish with a single memory.

\subsection{Completion from one memory}\label{finish}

A memory $M$ has possible support subspaces $S_i\subseteq M$.
Put
\[
 P_i=\Pi_{S_i^\perp},\qquad G=\sum_iP_i,\qquad
 g=\min\{1,\sqrt{\lambda_{\min}(G)}\}.
\]
Before capping, the square is the minimum sum of squared distances
to the $S_i$ over unit vectors. Thus $g>0$ exactly at zero joint
intersection.

\begin{lemma}\label{complete}
Suppose that no proper split satisfies \eqref{cross}. For each
$g_0>0$ there is a finite call budget depending only on $g_0$ and
the devices such that, given one memory with $g\ge g_0$, the tester
can exclude perfectly on all the indicated supports. The budget
is independent of $\dim M$.
\end{lemma}

\begin{proof}
\emph{A signed operator on a block of probes.}
Write $d=\dim X$, take a copy $X'$ of $X$ and use the normalized
maximally entangled vector $\Phi$ on $X\otimes X'$. Between vectors
$(U\otimes I)\Phi$ and $(V\otimes I)\Phi$ the form $I_Y\otimes Z'$
has matrix element $\Tr(U^*V(Z')^{\mathsf T})/d$. For each ordered
proper split a complex-linear functional annihilating $V_{A,B}$ and
equal to one at $I$ exists. Represent it by this pairing, giving
$\Tr Z'/d=1$ and zero compression from $K_B$ to $K_A$ in Choi
coordinates. No positivity or Hermiticity is imposed on $Z'$.

Apply \eqref{split} to this operator and the subspaces $K_i$.
Tensor the $b=2^r-2$ slots over ordered proper splits. As before,
disjoint left and right marks would require a split putting the
right marks first and the left marks second. Such a split can be
proper unless one mark set is all of $C$. Hence besides doubly
marked terms there can be terms marked for every label on one side.
Take the Hermitian part of the product. On
$J=(Y\otimes X')^{\otimes b}$ this gives, up to wire order,
\begin{equation}\label{signed}
\begin{aligned}
 Z&=I_{Y^{\otimes b}}\otimes Z',\qquad \Tr Z'/d^b=1,
 & Z&=\sum_i Z_i+W+W^*,\\
 R_i&=\Pi_{(K_i^{\otimes b})^\perp},
 & Z_i&=Z_i^*=R_iZ_iR_i,\qquad R_iW=W\quad(\text{all }i).
\end{aligned}
\end{equation}
Here $Z'$ denotes the resulting reference matrix. The matrix $W$
contains half the sum of the all-left terms and the adjoints of the
all-right terms, with the same half factor.

\lead{Realization of a continuing instrument}
Call $0<B\le I_M$ attainable if a deterministic continuation is
perfect on every filtered space $\sqrt B S_i$ at its respective
truth. This specifies the test on the successful branch of the filter.
We fill the remaining effect $I-B$ only at the end of the construction.
We use the following elementary instance of tester normalization
(cf.\ \cite{CDP}). In formal coordinates on $M\otimes J$, let
$L_\alpha$ be square roots of immediate effects and Kraus operators
of any continuing map. Suppose after reordering that
\begin{equation}\label{instr}
 \sum_\alpha L_\alpha^*L_\alpha=I_{Y^{\otimes b}}\otimes U,\quad
 U\ge0,\qquad \Tr_{(X')^{\otimes b}}U/d^b=B .
\end{equation}
If the formal action on $S_i\otimes K_i^{\otimes b}$ followed by the
specified deterministic continuation is perfect, $B$ is attainable.

Indeed append the $b$ probes and act by $\sqrt U$ on memory and
references before transmission. The resulting preparation map $V$
has $V^*V=B$ by contraction with the entangled vectors. After the
initial filter use the isometry $VB^{-1/2}$. Postprocess the outputs
and retained wires by
$L_\alpha(I\otimes\sqrt U)^+$, with $+$ the Moore--Penrose inverse.
Their squared operators sum to the support projection of
$I\otimes U$, so complete arbitrarily on the kernel. In every Kraus
history, $\sqrt U$ commutes past the maps on the transmitted halves.
The inverse then cancels it since every $L_\alpha$ kills the kernel
by \eqref{instr}. More explicitly, let $x$ be the original memory
vector and $z$ the vector produced by a Kraus history on the $b$
unmodified probes. After the filter, isometry and calls the vector
is $(I\otimes\sqrt U)(x\otimes z)$ in the reordered wires. Thus
\[
 L_\alpha(I\otimes\sqrt U)^+(I\otimes\sqrt U)(x\otimes z)
                    = L_\alpha(x\otimes z).
\] This gives the formal output \emph{vectors},
including those passed on to the old test. There is no observation
of a device environment.

\lead{Positive effects}
Put $c=t=1/(2r)$, $D=I-cG$, $D_i=DG^{-1}P_i$. Then
$\sum_iD_i=D$ and $D_iP_i=D_i$. Define
\[
 L'_i=D\otimes Z_i+D_i\otimes W+D_i^*\otimes W^*,\qquad
 \sum_i L'_i=D\otimes Z.
\]
The terms kill $S_i\otimes K_i^{\otimes b}$ on the right by
$Z_i,D_i,W^*$ respectively. The mixed term uses a memory complement
on the right and a channel complement on the left.

For $\eta=1/N$ set
\[
 B_j=(c/2+jC_1\eta^2)G+j\eta D,\qquad 0\le j\le N.
\]
Choose $C_1$ as below and $N$ large enough that $C_1/N\le c/2$.
The sequence increases from $cG/2$ to $I-(c/2-C_1/N)G$, so
$cg_0^2 I/2\le B_j\le I$. The filter $B_0$ is attainable by
normalizing the subeffects $cP_i/2$ by congruence with $B_0^{-1/2}$.

Assume $B=B_j$ attainable. In a fresh initial block use the formal
immediate effects
\begin{equation}\label{Yi}
              Y_i=tB\otimes R_i+C_1\eta^2P_i\otimes I_J+\eta L'_i .
\end{equation}
Write $a=tcg_0^2/2$. Require $\eta\norm D\max_i\norm{Z_i}\le a/2$.
The first term absorbs the signed $Z_i$ term leaving at least
$(a/2)I\otimes R_i$. On a vector $x$ put
$u=\norm{(I\otimes R_i)x}$, $v=\norm{(P_i\otimes I)x}$.
The mixed terms subtract at most $2\eta\norm{D_i}\norm W uv$.
Completing the square gives positivity for
$C_1\ge2\max_i\norm{D_i}^2\norm W^2/a$. These choices are uniform
since $\norm{G^{-1}}\le g_0^{-2}$ and $\norm D\le1$.
In particular one can fix $C_1=2g_0^{-4}\norm W^2/a$ and then
choose $N$ to meet both restrictions. A step of size $\eta$ uses
only order $\eta^2$ of the additional memory effects.

For continuation apply $\sqrt B\otimes\sqrt{F_b}$ with
$F_b=I_J-t\sum_iR_i\ge0$, then trace out $J$. The memory lies in
$\sqrt B S_i$, so run the old deterministic continuation. The sum
of \eqref{Yi} and $B\otimes F_b$ is
\[
           (B+C_1\eta^2G)\otimes I_J+\eta D\otimes Z .
\]
It is positive by construction and has the output-identity factor
of \eqref{instr}. Its normalized reference trace is $B_{j+1}$ by
\eqref{signed}. Thus the preparation isometry uses the \emph{next}
filter, proving attainability by induction. Finally fill $I-B_N$
by immediate effects $(c/2-C_1/N)P_i$ alongside the $\sqrt{B_N}$
branch. This deterministic test needs at most $bN$ calls.
\end{proof}

\subsection{Amplifying the distance and finishing the proof}

If $h=\infty$, probe with a maximally entangled vector on the
nonzero stabilized $H_j$ and a reference of that dimension.
The output supports in vectorized coordinates are $K_i|_{H_j}$.
By stabilization all their common maps vanish on $H_j$. The
intersection is zero, so \lem{complete} finishes in finite time
when there is no split obstruction.

For finite $h\ge2$ we show that one call can replace any supports
of gap $g>0$ by supports with
\begin{equation}\label{amplify}
                    g_{\rm new}\ge c_*g^{1/h},
 \qquad 0<c_*<1
\end{equation}
for a constant of the device family. Set $u=g^{1/h}$ and
\[
 A=\sum_{j=0}^{h-1}u^{h-1-j}\Pi_{E_j},\qquad
 B=(I-tG)^{1/2},\qquad t=1/(2r).
\]
Use the normalized vectorization of $A$ as probe in a principal
branch with memory operator $B$. In orthogonal branches indexed by
$l\in C$ use the full maximally entangled probe with memory operator
$\sqrt t P_l$. Keep the branch register coherent. The squared memory
operators sum to identity, so this preparation is an isometry.
The same unknown channel acts on the input in all branches.

Identify the output and reference with matrices with Hilbert--Schmidt
norm. On a simple tensor of a memory vector and a Kraus operator the
action is linear in both. Thus for truth $i$ the new support is the
image of $S_i\otimes K_i$ under
\begin{equation}\label{image}
 z_i\longmapsto
 \left(\frac{(B\otimes\mathcal R_A)z_i}{\norm A_{\rm HS}},
        \left(\sqrt{t/d}\,(P_l\otimes I)z_i\right)_{l\in C}\right),
 \qquad \mathcal R_A(U)=UA .
\end{equation}
Here one preimage serves \emph{all} branches of each image, since
each Kraus map acts on the entire superposition. Measuring the
branch register at preparation would lose this property.

Suppose a unit vector $y$ is within $\varepsilon$ of every image
space, and select images within that distance. Flag $i$ vanishes
in the image at $i$. Hence every flag of $y$ has norm at most
$\varepsilon$, and every flag of any selected image at most
$2\varepsilon$. Summing squares and using $G\ge g^2I$ gives
$\norm{z_i}\le C\varepsilon/g$ with a family constant. On input
layer zero the principal contribution is bounded by
$Cu^{h-1}\varepsilon/g=C\varepsilon/u$.

For $j\ge1$ compare the principal components on the columns in
$H_{j-1}$. Since $\norm{B^{-1}}\le\sqrt2$ and
$1\le\norm A_{\rm HS}\le\sqrt d$, undoing $B$ and the smallest
weight there bounds the pairwise differences of the unweighted
restrictions by $C'\varepsilon/u^{h-j}$. For fixed spaces $V_i$,
the map on $\bigoplus_i V_i$ taking all pairwise differences has
kernel the diagonal copy of $\bigcap_i V_i$. Its inverse on the
kernel complement is bounded on its image, uniformly after tensoring
with any $M$. Take $V_i=K_i|_{H_{j-1}}$, relaxing the memory
restriction to all of $M$. The tuple of restrictions is therefore
within $C''\varepsilon/u^{h-j}$ of a common tuple which vanishes on
$H_j$ by \eqref{height}. In particular the unweighted layer $j$
has this norm bound. Restoring $u^{h-1-j}$ again gives a bound of
order $\varepsilon/u$. Summing the finitely many estimates in
\eqref{image} gives $1=\norm y\le C'''\varepsilon/u$.
Minimizing over unit vectors proves \eqref{amplify}, decreasing
$c_*$ if necessary to account for the cap.

Design a tester for $m$ growth calls using hypothetical initial
lines through
\[
        v_i=\sqrt{1-s^2}\,e_0+s e_i,\qquad s=\exp(-h^m),
\]
where $e_0,(e_i)_{i\in C}$ are orthonormal. The sum of the first
two complementary projections has least eigenvalue
$1-|\ip{v_1}{v_2}|=s^2$, so $g\ge s$. After $m$ calls the gap is
at least $e^{-1}c_*^{h/(h-1)}$. In the absence of an obstruction,
\lem{complete} uses at most a fixed further $q_0$ calls. This is
one tester independent of the unknown label. Its wrong effect on
the initial memory at truth $i$ is a positive contraction killing
$v_i$. Actually prepare the common $e_0$. Its squared distance
to each line is $s^2$, giving
\[
                     p_{m+q_0}\le r\exp(-2h^m).
\]
This bounds the limit in \eqref{mono} away from zero. For all sufficiently large $n$ we now have
$\ell h^n/2\le-\log p_n\le2\ell h^n$. The upper estimate bounds
what any test can achieve. The lower estimate, with strict slack
above $\log(1/\delta)$, ensures a test of error below $\delta$
even for an infimum. Taking two logarithms gives the query estimate. If corresponding Kraus
spans are unchanged, the two Choi matrices for each label dominate
one another up to fixed positive factors on their common support.
By complete positivity of the scaled differences, replacing slots
one at a time in a tester changes outcome probabilities by at most
these factors per slot in either direction. The finite log optima
therefore differ by $O(n)$, which preserves $\ell$. This comparison
gives no such remainder about $\ell h^n$ for one arbitrary family.

Finally, identical channels give sum error one by normalization.
For distinct channels measure normalized Choi states repeatedly with
a fixed informationally complete POVM. Such a POVM can randomly
select a binary effect from a finite spanning set of Hermitians
consisting of effects and record the choice. Distinct Choi states
give distinct laws. Nearest empirical frequencies misidentify the
equivalence class with exponentially small probability by bounded
independent-variable concentration at a fixed positive separation.
For single exclusion choose a label outside the estimated class.
This supplies exponential achievability and completes the proof of
\thm{regime}.

\subsection{Decisions, occurrence and examples}

For arbitrary decisions first remove the case of a universal answer.
A conflict of identical channels forces risk bounded away from zero.
Otherwise each identical-channel class admits a common answer, so
the empirical procedure gives exponential achievability. By
\eqref{conflicts} any ordinary exponential conflict then gives
$-\log P_n=\Theta(n)$. All perfect conflicts give finite perfection.
In the remaining case $\log(-\log P_n)=\Theta(n)$ without finite
perfection. The budget division gives no common sharp base. For
scalar input a nonzero cross product spans the identity, and height
is one or infinite according to whether the joint support is nonzero
or zero. This recovers \thm{state}. Ordinary exponential order alone
does not imply equality of $E_-$ and $E_+$.

\begin{proposition}[Occurrence of answers]\label{occur}
Let $U_i$ denote state supports or device Kraus spans. In addition to
finite perfection with zero effects allowed, requiring every answer
to occur at some truth is equivalent to the extra condition
\[
         \forall d\quad\exists j\quad\forall i\in B_d
               \qquad U_j\not\subseteq U_i .
\]
\end{proposition}
\begin{proof}
Containment would give state or Choi domination up to a constant,
so any answer vanishing at $i$ vanishes at $j$. Conversely choose
$d$ randomly with positive weights. For each $i\in B_d$ test the
complement of $U_i$ on a separate specimen or normalized Choi probe.
Give $d$ upon joint success, otherwise run the perfect test afresh.
Success is impossible on any wrong label and positive on the
\emph{same} witnessing $j$ for all these tests. An empty set of tests
succeeds surely. Use the maximum branch length as budget and
pad shorter branches.
\end{proof}
For occurrence at every valid truth replace the existential condition
by the requirement for each such truth. For example the two qubit
basis states and $I/2$ permit perfect single exclusion, but the outcome
excluding $I/2$ can never occur. This distinction is relevant to
the conventions in \cite{Roy,VR}.

\lead{A reduction to binary devices}
The qualitative separation between adaptive and parallel exclusion
can already be obtained from binary examples. Take channels $U,V$
with the same input and output spaces. Set $\Phi_1=U,\Phi_2=\Phi_3=V$
and, with $0<c<1$, let
\[
 \Psi_i=c\Phi_i\ \oplus\
           \bigoplus_{j\ne i}\frac{1-c}{2}\,\id_{\{i,j\}} .
\]
Use a common output sector for the first summand and one tagged copy
of the input per unordered pair, zero in absent sectors. Any pair
flag allows exclusion of the missing label. For both causal and
parallel testers separately,
\begin{equation}\label{binarydevice}
                p_n(\Psi_1,\Psi_2,\Psi_3)=c^n p_n(U,V).
\end{equation}
Indeed the history of only common sectors has probability $c^n$
at every truth, also under adaptation after padding. The channels
are block diagonal, so this branch contributes nonnegatively and
after division by $c$ per slot induces an ordinary binary tester.
Merge outcomes 2 and 3 on that branch. Conversely run a binary test
there and use the safe answer on any other history. Each pair
identification has sum error at least $[(1-c)/2]^n$ by its shared
flag history and at most exponentially small error by distinctness.

Thus the binary detector in \cite{VN} yields doubly exponential
adaptive decay with only exponential parallel decay. The pair in
\cite[Secs.~3--4]{HHLW} gives adaptive perfection in two calls.
For its parallel floor those authors exhibit a positive definite
linear combination $P$ of cross Kraus products. In a parallel probe
the expectation of $P^{\otimes n}$ is at least
$\lambda_{\min}(P)^n$. If the sum of absolute coefficients is $a$,
some pair of unnormalized histories has overlap at least
$(\lambda_{\min}(P)/a)^n$. Their norms are at most one, so inserting
the effects as in \eqref{charged} gives an exponential floor.
These deductions from binary results use exact conditional
duplication. The general proof above needs no such sector.

\begin{example}[Changing the two tests independently]\label{devices}
Use a qubit input with basis $0,1$. For $i=1,2,3$ use one Kraus
operator per listed orthogonal output flag. Scale all displayed
matrices by $1/5$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Flag & Matrix before scaling\\
\midrule
$a$ and $b$ (scalar) & $(1,0)$ and $(i-1,1)$ respectively\\
Each unordered pair containing $i$ & $I_2$\\
$z$ & $I_2$ at 1, $H=\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$ at 2 and 3\\
\bottomrule
\end{tabular}
\end{center}
If $T_{if}$ denotes a listed matrix before scaling, add one further
Kraus operator $\big(I-\sum_f T_{if}^*T_{if}/25\big)^{1/2}$ on a
private output flag of label $i$. This is positive since the squared norms before scaling sum
to at most $1+5+2+9=17<25$. Each pair shares a scaled isometry
with probability $1/25$ per call, ruling out faster than exponential
pair identification.

Intersections are componentwise. Only $a$ is initially common to
all. On restriction to the line through $\ket1$, $b$ becomes common
and has zero kernel there. Thus $h=2$. With $P=\ray0$, the three
singleton-first spans are $\Span\{P,H\},\C P,\C P$. Indeed the pair
flags common to the other two are absent from the singleton and the
$I,H$ lines at $z$ differ. None contains $I$, so the base is two.
The common span kills $\ket1$ and cannot support a channel.

For any purified parallel probe with reference the all-$z$ histories at 1
and at both 2 and 3 have norms at most one and overlap at least
$25^{-n}$ since $H\ge I$. Inserting the three effects gives
$p_n^{\rm par}\ge25^{-2n}/3$. Replacing $H$ by $\diag(2,1)$ keeps
$h=2$ and gives $I=H-P$, hence ordinary exponential adaptive decay.
Instead keep $H$ and delete $a$. Then $h=\infty$ and the spans are
$\C H,0,0$, so adaptive perfection is finite. Recompute the private
square roots in both variants. The same parallel floor survives
both changes. A common completely depolarizing admixture of fraction
strictly between zero and one makes all spans full with the channels
still distinct, hence $h=1$. At fraction one they coincide.
\end{example}

\section{Readable flags and pure conditional states}\label{flags}

We return to independent preparations of one fixed label. Two
elementary tools will serve both this section and the full-rank
problem. For a probability law $q$ write $H(q)=-\sum q_x\log q_x$
and $D(q\|p)=\sum q_x\log(q_x/p_x)$, using zero for terms of zero
mass and infinity for positive mass over a zero denominator.

\lead{Types}
A type is an empirical law of a word. On $d$ symbols there are at
most $(n+1)^d$ types. Under $p^{\otimes n}$ the mass of type $q$
is between $(n+1)^{-d}e^{-nD(q\|p)}$ and $e^{-nD(q\|p)}$.
Indeed for the sampling law $q$ the count vector $nq$ is a mode.
Moving one count from a coordinate above its target to one below
increases the multinomial mass, by the ratio of successive factorials.
The mode has probability at least the reciprocal of the number of
types. Changing from $q$ to $p$ multiplies that probability by
$e^{-nD(q\|p)}$.

\lead{Gram matrices}
If $V$ has unit columns and $G=V^*V$, then the compressions
$G_d=V^*M_dV$ of a POVM are exactly all positive decompositions
$\sum_dG_d=G$. Indeed $0\le G_d\le G$ kills $\ker V$.
Use $(V^+)^*G_dV^+$ on the column span and assign its orthogonal
complement to any outcome. This includes dependent columns.
The observation is part of the pure transformation and exclusion
framework \cite[Thm.~3]{CJW}, \cite[Thm.~3.2]{JRS}.
The issue here is to distribute the diagonals with differing costs.

\subsection{A formula on each flag face}

Suppose that in one common orthogonal decomposition
\begin{equation}\label{flagmodel}
       \rho_i=\bigoplus_{x\in\X}p_i(x)v_{ix}v_{ix}^* ,
\end{equation}
where $v_{ix}$ is unit when $p_i(x)>0$. These are physically
readable flags. Full rank on the whole space would force every block
to be one dimensional. Allow the general wrong sets $B_d$ of
\sect{states}.

For nonempty $F\subseteq\X$ and $q$ with support \emph{exactly} $F$,
retain labels positive throughout $F$. Group them by equality of
conditional rays at every $x\in F$. For a group $a$ use any
representative $v_{ax}$. For distinct groups put
\[
 c_{ad}=\min_{i\in a\cap B_d}D(q\|p_i),\qquad
 J_{ab}=-\sum_{x\in F}q_x\log|\ip{v_{ax}}{v_{bx}}|^2 .
\]
Empty minima are infinite, and a zero overlap anywhere on $F$ gives
$J_{ab}=\infty$. Define
\begin{align}
 T(c,c',J)&=\min\{c+J,\ c'+J,\ (c+c'+J)/2\},\notag\\
 R_F(q)&=\min\left\{\min_a\max_d c_{ad},\
                \min_{a<b}\max_d T(c_{ad},c_{bd},J_{ab})\right\}.
 \label{face}
\end{align}
There is no finite ceiling if no label is retained. Different rows
and different pairs may choose different answers.

\begin{theorem}[Flag exponent]\label{flagthm}
For \eqref{flagmodel} the ordinary exponent exists in the extended
reals and equals
\[
              E_-=E_+=\inf_{\varnothing\ne F\subseteq\X}\
                     \inf_{q:\,\supp q=F} R_F(q).
\]
A limit within a face keeps its groups and orthogonality pattern.
The smaller face is also tested separately.
\end{theorem}

\begin{proof}
Measuring the entire flag record loses no information, since pinching
effects into record blocks preserves all probabilities. Words of a
type are equivalent by permutation. Conditioned on one word, choose
phases so one product column per group suffices. Its Gram matrix has
$|G_{ab}|^2=e^{-nJ_{ab}}$. Let $w_{ad}$ sum, over the wrong labels
of group $a$, their prior times the full type mass. At finite cost
it lies between $\pi_{\min}(n+1)^{-|\X|}e^{-nc_{ad}}$ and
$e^{-nc_{ad}}$, and otherwise vanishes. The minimum contribution of
the type is
\[
             \min_{G_d\ge0,\ \sum_dG_d=G}
                           \sum_{a,d}w_{ad}(G_d)_{aa}.
\]
Record blocks can be optimized independently.

Let $D_0=|\D|$. Each row has some diagonal contribution at least
$1/D_0$. For a pair with $z=G_{ab}\ne0$ some piece has entry of
modulus at least $|z|/D_0$. Its two diagonals $\alpha,\beta$ are
at most one and have product at least $|z|^2/D_0^2$. Each is
therefore at least that much. Charging either one separately, and
also using
\[
 w_{ad}\alpha+w_{bd}\beta\ge2\sqrt{w_{ad}w_{bd}\alpha\beta},
\]
gives the three bounds in $T$ up to polynomial factors. Zero
weights remove the corresponding restrictions. Thus any finite
$R_F(q)$ gives a lower bound on error of an inverse polynomial
times $e^{-nR_F(q)}$. For each fixed $q$ choose types on the same
face approaching it for all sufficiently large $n$. Finite ceilings
are continuous there by \eqref{face}. This bounds $E_+$ by the
stated infimum.

Conversely fix any finite $R\ge0$ at most that infimum. For finite
$R$ the inequality $R\le T(c,c',J)$ says precisely
\begin{equation}\label{caps}
                 [R-c]_++[R-c']_+\le J ,
\end{equation}
by expanding the left side as a maximum of four affine expressions,
with $[R-\infty]_+=0$. Types with no feasible labels contribute zero. For $r$ labels take
$\kappa=1/(2r)$.
Choose a fixed integer $K$ so that whenever every present flag occurs
at least $K$ times, distinct groups have overlaps at most $\kappa$.
They differ at some present flag, and there are only finitely many
distinct conditional ray pairs.

For each nonzero $z=G_{ab}$, $a<b$, choose an answer satisfying
\eqref{caps}, and set $A=e^{-n[R-c_{ad}]_+}$,
$B=e^{-n[R-c_{bd}]_+}$. Give it a positive pair piece with
off-diagonal $z,\bar z$ and diagonals $u,v$ obeying
\[
 uv=|z|^2,\qquad u\le\min\{\kappa,A/\kappa\},\qquad
 v\le\min\{\kappa,B/\kappa\}.
\]
The product of the caps is $\min\{\kappa^2,A,B,AB/\kappa^2\}$,
at least $|z|^2$ because $AB\ge|z|^2$ and $A,B\le1$. Each row
spends less than half of its diagonal. Allocate its remainder to an
answer with $c_{ad}\ge R$. The cost is bounded by a fixed constant
times $e^{-nR}$ since $c+[R-c]_+\ge R$.

If any present flag occurs fewer than $K$ times, discard the slots
of all such flags. For large $n$ some slots remain. Recompute the
type, feasible labels and groups, allowing newly feasible labels.
For $l\le(K-1)|\X|$ discarded slots let $q'$ be the shortened type
and $\mathcal T_q$ the original type class. The label-wise comparison is
\[
  |\mathcal T_q|\prod_{x\in F}p_i(x)^{nq_x}
  \le n^l |\mathcal T_{q'}|
          \prod_{x\in\supp q'}p_i(x)^{(n-l)q'_x}.
\]
Indeed the ratio of multinomial coefficients is at most
$n!/(n-l)!$, and deleted probability factors are at most one.
The conditional decision probabilities on all originally feasible
labels are those of the shorter test, up to permuting slots.
Its cost bound therefore gives at most a polynomial times
$e^{-(n-l)R}$ per original type. Summing over types gives $E_-\ge R$.
Arbitrary fixed finite $R$ suffice at infinity, where \thm{state}
then gives finite certainty.
\end{proof}

\subsection{Single exclusion}

An absent label is free to exclude. With all labels present, one
group gives $\max_iD(q\|p_i)$, two give that maximum plus $J_{ab}$,
and three or more give infinity because a third group can receive
each pair piece without charge. The two-group rule also follows by
merging each group's outcomes into its least-weight label and doing
binary pure-state testing. For weights $a,b$ and squared overlap $p$
the optimum is $(a+b-\sqrt{(a+b)^2-4abp})/2$, by diagonalizing
the difference of the weighted projectors. This is between
$p\min(a,b)/2$ and $2p\min(a,b)$.

Take flag laws $(0.9,0.1),(0.1,0.9),(0.5,0.5)$. At both flags
the first two conditional rays agree and the third has squared
overlap $1/2$ with them. The average divergence to the first two
laws is $D(q\|(0.5,0.5))-\log 0.6$. The uniform type attains this
lower bound on the maximum, so the exponent is $\log(10/3)$.
The first pair's Chernoff coefficient is $0.6$. For either cross
pair the classical coefficient is strictly above $0.6$ since the
pointwise minima sum to $0.6$, the interior inequality is strict
and the endpoints give one. The conditional factor $1/2$ leaves
a coefficient strictly above $0.3$. Thus every binary rate is smaller,
using the binary Chernoff theorem \cite{NS,ACM}.

\section{Collective exponents for full-rank states}\label{spectral}

\subsection{The comparison and the exact region}

For the rest of the paper the task is single exclusion and the
input states are positive definite unless explicitly specified.
We write $p_n$ for the optimum sum error and use its lower and
upper exponents $E_-,E_+$. A conditional lower exponent at label
$i$ means $\liminf_n -n^{-1}\log\Tr(M_{i,n}\rho_i^{\otimes n})$
for a single sequence of joint POVMs.
Auxiliary states may be singular. Binary testing on a chosen pair
always gives a lower bound on $E_-$ by using zero effects for all
other labels \cite[Thm.~12]{MNW}. For $i,j$ this rate is
\[
 C_{ij}=\max_{0\le u\le1}-\log\Tr(\rho_i^u\rho_j^{1-u})
\]
by \cite{NS,ACM}. We will also use the log-Euclidean radius with
offsets $r_i\in\R$ on a nonempty subset $S$,
\begin{align}
 L_S(r)&=\min_\omega\max_{i\in S}\big(D(\omega\|\rho_i)-r_i\big)
 \notag\\
 &=\max_{s\in\Delta_S}
 \left[-\log\Tr\exp\Big(\sum_{i\in S}s_i\log\rho_i\Big)
                          -\sum_{i\in S}s_i r_i\right]. \label{lograd}
\end{align}
Here $\Delta_S$ is the probability simplex and
$D(\omega\|\rho)=\Tr\omega(\log\omega-\log\rho)$ with the entropy
term evaluated on the support. Finite-dimensional convex minimax
exchanges $\min_\omega$ with the maximum over weights, by compactness,
convexity of negative entropy and affinity in $s$. For fixed weights
subtract the relative entropy to the normalized exponential to
obtain the formula, using nonnegativity of relative entropy. Write
$L_{ij}=L_{\{i,j\}}(0)$. The radius on the full label set at zero
offset bounds $E_+$ from above \cite[Thm.~15]{JMMW}. We give a
spectral proof below.

Partition the labels into two nonempty groups $A,B$ covering all
labels. Require commutation \emph{within} each group. Let $a_i(x)$
and $b_j(y)$ be the eigenvalues in respective simultaneous eigenbases
$x,y$, and set $w_{xy}=|\ip xy|^2$. On cells with $w_{xy}>0$ define
probability laws
\[
 P_i(x,y)=a_i(x)w_{xy}\quad(i\in A),\qquad
 P_j(x,y)=b_j(y)w_{xy}\quad(j\in B).
\]
They extend the binary spectral laws of Nussbaum and Szko{\l}a
\cite{NS}. No measurement producing these joint laws is assumed.
Define
\begin{align}
 F_{A|B}(r)&=\min_Q\max_l\{D(Q\|P_l)-r_l\}\notag\\
 &=\max_{s\in\Delta_{A\cup B}}
 \left[-\log\Tr\left(\left(\prod_{i\in A}\rho_i^{s_i}\right)
              \left(\prod_{j\in B}\rho_j^{s_j}\right)\right)
                 -\sum_l s_l r_l\right]. \label{F}
\end{align}
Indeed, after the same minimax exchange the minimizing law is the
normalized geometric product $\prod_lP_l^{s_l}$. Summing that
product gives the trace by spectral expansion. This proves basis
independence even at degeneracies. Write $F=F_{A|B}(0)$ and
$L_*=\min_{i\in A,j\in B}L_{ij}$.

\begin{theorem}[Two commuting groups]\label{two}
For this covering partition,
\begin{equation}\label{sandwich}
          \min\{F,L_*\}\ \le\ E_-\ \le\ E_+\ \le\ F .
\end{equation}
Thus the limit equals the fixed-size expression $F$ whenever
$F\le L_*$, including equality. For arbitrary full-rank families
with at least three labels,
\begin{equation}\label{triple}
       E_-\ge\max_{i,j,k\ {\rm distinct}}\min\{L_{ij},L_{ik},L_{jk}\}.
\end{equation}
More generally, if all shifted cross radii $L_{\{i,j\}}(r)$ are
nonnegative, simultaneous conditional lower error exponents at least
$r_i$ are achievable for two groups exactly when $F_{A|B}(r)\ge0$.
For a partition into three or more nonempty internally commuting
groups, nonnegative shifted radii for every pair of labels in
different groups suffice.
\end{theorem}

Only lower bounds extend from a chosen subfamily by zero effects.
In particular for three labels a covering two-group partition needs
a commuting pair. For at least two labels such a partition exists
exactly when the graph joining noncommuting pairs is bipartite.
Its two color classes give the groups, with an arbitrary nontrivial
split for an edgeless graph. The inequality $F\le L_*$ is a separate
condition. For two singleton sides $F$ reduces to the binary
rate, with $F\le L_*$ by the Golden--Thompson inequality. If the
whole family commutes, measuring the common basis and excluding
a least likely label is optimal by diagonal compression. The
classical formula then holds without any cross inequality
\cite[Thms.~6--7]{MNW}.

\subsection{The spectral converse}

In each group's product eigenbasis form the pointwise minimum of its
$n$-copy matrices, giving subnormalized $C_A,C_B$. For their spectral
rows $x,y$ with eigenvalues $c_x,d_y$ set
\begin{equation}\label{W}
                  W_n=\sum_{x,y}\min(c_x,d_y)|\ip xy|^2 .
\end{equation}
Grouping degeneracies gives traces of products of spectral projections,
so any eigenbases can be used. In the product bases this is exactly
$\sum_{\omega^n}\min_l P_l^{\otimes n}(\omega^n)$. Each type contributes
its least mass. The type bounds of \sect{flags} and rounding the
minimizing law on the common support give $-\log W_n/n\to F$.

For any POVM put $M=\sum_{i\in A}M_i$. The sum cost dominates
$\Tr C_A M+\Tr C_B(I-M)$. Insert $M+(I-M)$ into each overlap
in \eqref{W}, use $|a+b|^2\le2(|a|^2+|b|^2)$ and charge the first
square to $c_x$, the second to $d_y$. Summing over the opposite
basis and using $M^2\le M$ and $(I-M)^2\le I-M$ gives
\begin{equation}\label{Wfloor}
                             W_n\le2p_n .
\end{equation}
This binary comparison yields the upper bound. To obtain a joint
measurement we must refine the choices on the two sides to individual
labels. Spectral overlap estimates also underlie identification
bounds \cite{Li,CL}. Here an outcome may have zero cost on both
of two given rows.

\subsection{Spectral subspaces with multiplicity}\label{high}

Averaging a POVM over permutations preserves all costs. See also
\cite[Sec.~3]{GW} for the use of this symmetry in binary testing. The invariant
matrix algebra is unitarily a direct sum of matrix algebras
$\bigoplus_b M_{D_b}\otimes I_{m_b}$. To recall the finite-dimensional
argument, decompose the unitary permutation representation into
orthogonal irreducibles, iteratively taking invariant complements.
Between inequivalent irreducibles the intertwining blocks vanish,
and on an irreducible the endomorphisms are scalars by Schur's lemma.
Grouping equivalent copies gives the displayed form. Each orbit of
pairs of basis words is specified by joint letter counts, and an
invariant matrix is constant on each orbit. Thus for local dimension $d$,
\[
        \sum_bD_b^2\le D_n=(n+1)^{d^2}.
\]
The multiplicity $m_b$ may be exponential. In a block use the
weighted matrices
\[
             R_{i,b}=m_b(\rho_i^{\otimes n})_b,\qquad
             P_{i,b}(r_i)=\mathbf1_{[e^{-nr_i},\infty)}(R_{i,b}).
\]
Then $\sum_{b,i}\Tr R_{i,b}M_{i,b}$ is the physical sum cost.
We suppress $b$ in local expressions.

\begin{lemma}[Strict spectral thresholds]\label{transition}
If $L_{\{i,j\}}(r)>0$, then for some $\gamma>0$ uniformly in blocks
\[
                   \norm{P_i(r_i)P_j(r_j)}\le e^{-\gamma n}.
\]
For $L_S(r)>0$ there is no sequence of blocks along unbounded lengths
containing unit vectors with all the projection probabilities for
$S$ tending to one. For $L_S(r)<0$ there are such vectors for all
large lengths, with total miss tending to zero. No assertion is made
at zero.
\end{lemma}

\begin{proof}
For a pair take $0\le u\le1$, $z>0$ and
$X_z=\rho_i^{zu}\rho_j^{z(1-u)}$. Inserting inverse powers on the
two high subspaces gives
\begin{align}
 \norm{P_iP_j}
 &\le e^{nz(ur_i+(1-u)r_j)}\norm{R_i^{zu}R_j^{z(1-u)}}\notag\\
 &= e^{nz(ur_i+(1-u)r_j)}m_b^z\norm{(X_z^{\otimes n})_b}\notag\\
 &\le e^{nz(ur_i+(1-u)r_j)}
                 \big(\Tr |X_z|^{1/z}\big)^{nz}. \label{small}
\end{align}
Indeed the trace of $|X_z^{\otimes n}|^{1/z}$ includes at least
$m_b$ copies of the $1/z$ power of that block's largest singular
value. This accounts for the entire multiplicity.
As $z\downarrow0$,
\[
           (2z)^{-1}\log(X_z^*X_z)
                    =u\log\rho_i+(1-u)\log\rho_j+O(z)
\]
by first-order expansion at identity. Thus the trace tends to the
log-Euclidean coefficient, a product limit related to the
two-parameter quantities in \cite{AD}. Choose $u$ with strict slack
in \eqref{lograd}, then fix $z$ small enough to give the exponential
bound.

For general $S$ with positive radius choose witnessing $s$. In
every block,
\[
 \lambda_{\max}\left(\sum_{i\in S}s_i\log R_{i,b}\right)
 \le n\log\Tr\exp\left(\sum_{i\in S}s_i\log\rho_i\right).
\]
Indeed exponentiating and tracing on the full tensor space includes
the multiplicity factor, and the exponential of the physical log sum
factorizes over sites. Each block log has norm $O(n)$ by full rank
and $m_b\le d^n$. Vectors as in the statement would force the left
side to be at least $-n\sum s_i r_i-o(n)$, contradicting strict slack.

For negative radius take $\omega$ with
$D(\omega\|\rho_i)+2\delta<r_i$ throughout $S$ for some $\delta>0$.
Under $\omega^{\otimes n}$ the separate spectral events
\[
 \rho_i^{\otimes n}\ge
       \exp[-n(-\Tr\omega\log\rho_i+\delta)]
\]
have probabilities tending to one by the law of large numbers in
each eigenbasis. Also $m_b\ge e^{n(H(\omega)-\delta)}$ with
probability tending to one, where $H(\omega)=-\Tr\omega\log\omega$.
The smaller sectors together have dimension at most
$D_n e^{n(H(\omega)-\delta)}$. On the typical spectrum of
$\omega^{\otimes n}$ the eigenvalues are at most
$e^{-n(H(\omega)-\delta/2)}$, and the atypical mass vanishes,
again by the law of large numbers on its positive eigenvalues.
The central sector projection commutes with each spectral test.
Together these bounds give expectation $1-o(1)$ for each physical
weighted high projection. The sum of the complementary projections
has expectation $o(1)$, so in some block a unit vector achieves at
most this total. Only marginal probabilities were used.
\end{proof}

For a pair in the negative case the maximum block overlap norm
therefore tends to one, by applying the two projections successively
to the common approximate vector. Taking all $r_i=R$ strictly above
the unshifted full radius also proves the state converse in
\cite{JMMW} for these inputs. In the block supplied by
\lem{transition}, some effect has expectation at least the reciprocal
of the label count on the vector. Projecting the vector onto that
label's high space changes the expectation by $o(1)$ by contraction.
The cost of that effect is at least $e^{-nR}$ times this projected
expectation. Let $R$ decrease to the radius.

\subsection{Assigning the overlaps}

\begin{proof}[Completion of the proof of \thm{two}]
First use a common threshold rate $R<L_*$. In each block choose a
joint eigenbasis for the weighted costs on each side. Retain a row
if \emph{any} label on its side has eigenvalue at least $e^{-nR}$
there. Its price is the \emph{minimum} eigenvalue there over labels
on its own side. For $q$ labels all omitted rows together cost at
most $qD_ne^{-nR}$, since every effect is a contraction.

Within a group the retained rows are orthonormal. Each cross inner
product $w$ has modulus at most $e^{-\gamma n}$ by applying
\lem{transition} to witnessing labels at the two endpoints and
taking the smallest of finitely many positive constants. If $N>0$
rows are retained set $\kappa=1/(2N)$. For large $n$, $|w|\le\kappa$
uniformly since $N\le2\sqrt{D_n}$. For each nonzero cross entry
give a positive two-row matrix to a label attaining the lower of the
two endpoint prices. In the order starting with that endpoint the
piece is
\[
                  \begin{pmatrix}|w|^2/\kappa & w\\
                                  \bar w &\kappa\end{pmatrix}.
\]
Only the first diagonal is charged. Indeed a label $i\in A$ pays
$\sum_x R_i(x)\ip{x}{M_i x}$ in its own basis, where $R_i(x)$
is the weighted eigenvalue. On retained rows these expectations
are the corresponding diagonals of the Gram piece for $i$.
The diagonals indexed by $B$ never enter this sum, and the same
reasoning holds with $A,B$ exchanged. The sum of expenditures on each row is less than
$1/2$. Assign the remaining diagonal to any label outside its group.
The pieces sum to the actual Gram matrix. The construction of
\sect{flags} gives one POVM on the block, including its orthogonal
complement. Use any POVM for $N=0$ and repeat each block effect
on the multiplicity identity.

By joint functional calculus the local price matrices are precisely
the blocks of $C_A,C_B$ multiplied by $m_b$. In \eqref{W} take the
same multiplicity basis for both sides. Cross-block overlaps vanish
and each block overlap occurs $m_b$ times. This factor is already
included in the price. Consequently
\begin{equation}\label{collective}
                  p_n\le qD_ne^{-nR}+4\sqrt{D_n}\,W_n
\end{equation}
for all sufficiently large $n$, since $1/\kappa\le4\sqrt{D_n}$.
Taking the supremum over strict $R<L_*$, including negative thresholds
when needed, proves \eqref{sandwich} with \eqref{Wfloor}.
This argument does not require exponential smallness at $R=L_*$.

For $a\ge3$ groups use $R$ below every cross radius. Now
$N\le a\sqrt{D_n}$. Assign each cross pair to a label of any
group different from both endpoint groups, using $|w|$ on both
diagonals. Neither row is charged, and
the remainder assignment works as before. Only the omitted cost
remains. Taking any three singleton groups and extending by zero
effects proves \eqref{triple}.

For the shifted statement use costs $(e^{r_i}\rho_i)^{\otimes n}$.
The product type calculation shifts divergences by $-r_i$, and the
cutoff at common rate $R$ becomes the original cutoff at $R+r_i$.
Thus both bounds hold with the shifted quantities for the minimum
tilted sum error, which need not be a probability. Its lower exponent
is nonnegative exactly when a single sequence attains the required
conditional lower exponents. In one direction take the optimizers
and bound each term by their sum. In the other, finitely many terms
with lower exponents at least zero give a sum with the same property.
In particular a target on the zero boundary is achieved in the
liminf sense, without requiring finite-length error at most
$e^{-nr_i}$ for every $n$.
\end{proof}

\subsection{An irreducible qutrit family}\label{qutrit}

Take $0<a<1/4$, $0<\lambda<1$ and a strictly positive probability
vector $p$ with $p_1=p_2$. Use the matrices
\begin{equation}\label{qfamily}
\begin{aligned}
 A_1&=\diag(a,1/2-a,1/2), & A_2&=\diag(1/2-a,a,1/2),\\
 v&=(\sqrt{p_x})_{x=1}^3, & B&=(1-\lambda)vv^*+\lambda I/3 .
\end{aligned}
\end{equation}
There is no nontrivial common reducing projection. Since $A_1$ has
simple spectrum such a projection must be diagonal, and $B$ has
every off-diagonal entry nonzero. Denote the laws on the diagonal
side by $a_i$, put $g_x=\sqrt{a_1(x)a_2(x)}$, $b_1=1-2\lambda/3$,
$b_2=\lambda/3$ and
\[
 Z_0=\sum_xp_x g_x,\qquad F_0=-\log Z_0,\qquad q_*(x)=p_xg_x/Z_0.
\]
By symmetry under exchange of the first coordinates and labels,
concavity of the objective in \eqref{F} permits equal weights on
$A_1,A_2$. Thus
\begin{equation}\label{qformula}
 F=-\log\min_{0\le t\le1}
      \sum_x g_x^{1-t}\big(p_x b_1^t+(1-p_x)b_2^t\big).
\end{equation}
When $b_1\ge1/2$, $F\le F_0$. Use the law supported on $y=v$
with conditional distribution $q_*$ on $x$. Its divergences to the
two diagonal laws are both $D(q_*\|p)-\sum_xq_*(x)\log g_x=F_0$,
and to the third law $D(q_*\|p)-\log b_1\le F_0$.

\begin{proposition}\label{qex}
For $p=(0.4,0.4,0.2)$ and $a=\lambda=10^{-12}$ the exponent equals
\eqref{qformula}, approximately $2.155387$ nats per specimen. In
particular $E_->2.151$, whereas every pair rate is below $1.3$.
\end{proposition}
\begin{proof}
Let $f$ be the coordinate of the small eigenvalue of $A_i$ and set
$X=\log(1/(2a)),\ Y=\log(3/\lambda)$. For each cross pair,
\[
 -\log A_i-\log B\ \ge\ (\log2)I+Xff^*+Y(I-vv^*).
\]
The last two terms on $\Span(f,v)$ have trace $X+Y$ and determinant
$XY|\ip fv|^2$. On the complement their sum is $YI$. At half tilt
this gives
\begin{equation}\label{crosslower}
 L_*\ge \tfrac12\left(\log2+
  \frac{X+Y-\sqrt{(X+Y)^2-4p_1XY}}2\right)-\log3 .
\end{equation}
The right side exceeds $2.37$, using $X>26.93$, $Y>28.72$,
monotonicity in the two positive coefficients, $\log 2>0.693$
and $\log 3<1.099$. Meanwhile $F\le F_0<\log10$. Trial $t=1/5$
in \eqref{qformula} gives coefficient less than $0.11635<e^{-2.151}$,
by taking fifth roots of $g_x^4 b_j$. For details, the four
roots (small $g$ first, $b_1$ before $b_2$ in each row) are
bounded above by the entries of
\[
 \begin{pmatrix}
 0.000012012 & 0.000000039\\
 0.57434918 & 0.001836
 \end{pmatrix},
\]
as can be checked by fifth powers. The decimal optimum is only
illustrative. The diagonal pair retains a common $1/2$ term and each
cross coefficient retains at least $0.6(1/2-a)$ by keeping $v$ and
the two larger coordinates. This proves the claims.
\end{proof}

\subsection{Why the inequality matters}\label{bias}

Equality $E_-=E_+=F$ can hold when $F>L_*$. For instance take
diagonal qubit laws with first probabilities $0.9,0.1$ on one side
and $0.5$ on the other. Then $F=-\log0.6$ by the symmetric radius,
and one cross radius is at most $D((0.9,0.1)\|(0.5,0.5))<F$.

It can also fail. Keep the first two laws but replace the third
state by $B=(1-\lambda)vv^*+\lambda I/2$ for
$p=(0.8,0.2)$, $v=\sqrt p$ componentwise and $\lambda=10^{-2000}$.
At relative weights $s=(1-\log4/\log9)/2,1-s$ for the diagonal
laws, the two top-ray contributions before rescaling are both $0.12$.
Give $B$ weight $\beta=0.0025$ and multiply the others by $1-\beta$.
The coefficient is at most
$0.24\,10^\beta+(\lambda/2)^\beta<e^{-1.42}$, so $F>1.42$.

But $vv^*\le(26/9)A_1$ since $v^*A_1^{-1}v=26/9$. Pair $v^{\otimes n}$
with its normalized projection onto a type approaching
$q=(0.44,0.56)$ at all lengths. The squared overlap is the type
probability, with exponent $D(q\|p)$. Charge outcomes 1 and 3 on
the first vector, and outcome 2 on the type vector, an eigenvector
of $A_2^{\otimes n}$. The argument of \eqref{charged} gives
\[
 E_+\le D(q\|p)+
 \max\left\{\log(26/9),-\log(1-\lambda/2),-\sum_x q_x\log a_2(x)\right\}
 <1.386 .
\]
Thus the conclusion at $F$ cannot be inferred solely from internal
commutation, even with just one label on the other side.

\section{Collective measurements and classical records}\label{records}

\subsection{What is repeated}

Grouping $k$ copies into a quantum input and allowing a joint
measurement over all blocks preserves both exponents per specimen.
Indeed $p_n$ is nonincreasing, so intermediate lengths are sandwiched
between consecutive multiples of $k$. A different operation fixes a
finite POVM on $k$ copies and measures each block separately. For its
outcome laws $P_i$ the optimal exclusion rate of the independent
classical records is the classical radius divided by $k$, by the
type argument above. Write
\begin{equation}\label{measured}
 \M=\sup_{k\ge1}\ \sup_{\rm POVM}\ \max_{s\in\Delta}
               -\frac1k\log\sum_y\prod_i P_i(y)^{s_i}.
\end{equation}
Full rank gives common support after removing zero effects.
This is the regularized measured lower bound of
\cite[Eqs.~(165), (170)]{MNW}. If $\M_n$ denotes the supremum in \eqref{measured} with $k=n$
fixed, then $\lim_n\M_n=\M$. For every fixed $k$, repeating the same
measurement on $\lfloor n/k\rfloor$ blocks and ignoring the tail
raises the coefficient at a fixed tilt to that power. Thus
$\M_n\ge k\lfloor n/k\rfloor\M_k/n$. Taking a liminf and then
the supremum over $k$ gives one inequality, and $\M_n\le\M$
gives the other. This addresses the measured limit discussed
after \cite[Eq.~(173)]{MNW} in the present setting. It gives no such
argument for the unrestricted optimum. In particular $-\log p_k/k$
is the optimum at one length, with no implication that repeating
its optimizer yields that rate on classical records.

\begin{theorem}[Fresh blocks with classical feedback]\label{feedback}
For full-rank states any sequence of protocols measuring fresh
disjoint blocks of predictable lengths at most $k_{\max}(n)=o(n)$,
with finite classical records and no quantum memory between blocks,
has upper error exponent at most $\M$. Some sequence in this
class has an ordinary error exponent equal to $\M$.
\end{theorem}

\begin{proof}
Pad unused sites with trivial measurements and use at most $n$
nonempty stages. Given the history, both the next length $k$ and
the POVM can be selected adaptively. Finite random choices may be
included in the record with the same conditional law under every
truth and the reference below. For that POVM choose a reference law
$Q$ minimizing $\max_i D(Q\|P_i)$, at most $k\M$. One may take
the normalized geometric product at an optimizing weight by the
minimax argument for \eqref{F}. Indeed a minimizing law paired with
a maximizing weight forms a saddle point and the geometric minimizer
for that weight is unique.

Full rank gives $e^{-Ck}\le P_i(y)/P_j(y)\le e^{Ck}$ for a fixed
$C$ by operator comparison and tensoring. Normalization of the
geometric product implies $|\log(Q(y)/P_i(y))|\le2Ck$.
Generate the reference path by these conditional laws. For each
truth subtract the conditional means from the successive log
likelihood ratios under this reference. The resulting martingale
differences are orthogonal in mean square, with zero increments
after stopping. Their sum has variance at most
$4C^2\E\sum k^2\le4C^2 n k_{\max}=o(n^2)$. The sum of the means
on every path is at most $n\M$. Chebyshev's inequality and a union
bound therefore give, except on reference mass $o(1)$, simultaneously
for all $i$ and every fixed $\eta>0$,
\[
               P_{i,\rm path}\ge Q_{\rm path}e^{-n(\M+\eta)} .
\]
Summing final decision probabilities on these good histories gives
sum error at least $(1-o(1))e^{-n(\M+\eta)}$. This proves the
converse. For achievability choose for each integer $j\ge1$ a
measurement of length $k_j$ with repeated rate above $\M-1/j$.
The radius is finite by the uniform likelihood ratio bound.
Choose increasing cutoffs $n_j\ge j k_j$ so large that for all
$n\ge n_j$ repetition of this measurement, ignoring the remainder
and decoding optimally, gives normalized negative log error at
least $\M-2/j$. Such cutoffs exist by the classical type limit.
Use design $j$ for $n_j\le n<n_{j+1}$. Then $k_j/n\le1/j$,
so the converse and the achieved lower rates give the asserted limit.
\end{proof}

For controlled binary observations see \cite{NAV}. With a fixed
finite menu of equal-length measurements one can also view the
choice as the input of a classical channel and apply
\cite[Thm.~29]{JMMW}. The variance estimate permits changing menus
and lengths. It makes no assertion about coherent storage or a
final block of linear size.

\subsection{An explicit separation on three levels}

\begin{lemma}\label{raybound}
Let $U,V$ be the output laws of any POVM on two pure states with
squared overlap $p$. For $0<t<1$,
\[
                     \sum_y U(y)^{1-t}V(y)^t\ge p^{\max(t,1-t)} .
\]
\end{lemma}
\begin{proof}
Cauchy--Schwarz applied to each effect in the overlap yields $\sum_y\sqrt{U(y)V(y)}\ge\sqrt p$. For $t\le1/2$ interpolate
by H\"older between the coefficient at $t$ and $\sum V=1$. The
root sum is bounded above by the coefficient at $t$ to power
$1/(2(1-t))$. Exchange the inputs for the other half.
\end{proof}

\begin{proposition}\label{qmeasure}
For the irreducible triple of Proposition~\ref{qex},
$\M\le1.960<2.151<E_-=E_+$. Within the family \eqref{qfamily}
the additive gap can diverge while every binary rate stays bounded.
\end{proposition}
\begin{proof}
For any $k$-copy measurement write $Z$ for the coefficient in
\eqref{measured} at weights $(s_1,s_2,t)$. Put $e=\ket3$, the third
coordinate. Both $A_i$ dominate $ee^*/2$. For $1/2\le t<1$, use
also $B\ge b_1 vv^*$ and apply \lem{raybound} to the $k$th powers
of $e,v$. The resulting bound is
\[
              -k^{-1}\log Z\le(1-t)\log2+t\log5-t\log b_1<1.960.
\]

For $0<t\le1/2$ repeat this same measurement $m$ times, taking $m$
a multiple of 250. The coefficient becomes $Z^m$. On $n=mk$
sites project $e^{\otimes n}$ to the spectral type of $B$ with
fraction $q=233/250$ on $v$ and the rest on $v^\perp$, and normalize
to $w_n$. The squared overlap is the binomial mass of that type
with exponent $D_q=D((q,1-q)\|(0.2,0.8))$. The state $B^{\otimes n}$
dominates $e^{-nC_q}w_nw_n^*$ where
$C_q=-q\log b_1-(1-q)\log b_2$. These directions are solely
comparison witnesses. Apply \lem{raybound} to the repeated POVM on
$e^{\otimes n},w_n$ and let $m$ grow at fixed $k$. This gives
\begin{equation}\label{tightcap}
              -k^{-1}\log Z\le(1-t)(\log2+D_q)+t C_q<1.960 .
\end{equation}
Indeed $\log2+D_q<1.95989$ and $C_q<1.95362$. For example
the two inequalities follow on multiplying by $250$, exponentiating
and comparing
$2^{250}(233/50)^{233}(17/200)^{17}$ and $b_1^{-233}b_2^{-17}$
with the corresponding exponentials. The Taylor sum through degree
$120$ at either positive decimal bound, raised to power $250$,
already exceeds its respective left side.
At $t=0$ the common coordinate gives a bound $\log2$, and at $t=1$
the rate is zero. The estimate is uniform in the original block
and measurement. Equivalently the first half of the tilt interval
can be treated by sandwiched R\'enyi data processing \cite{FL}
at order $1-t$ with the pure state first. It gives the ceiling
\[
 (1-t)\big[\log2-\log(0.2 b_1^{t/(1-t)}+0.8 b_2^{t/(1-t)})\big]
\]
by tensorization and the rank-one power formula. Evaluating the
scalar Gibbs upper bound on the negative log at $q$ again yields
\eqref{tightcap}.

For the diverging gap take
\[
 p=((1-\delta)/2,(1-\delta)/2,\delta),\qquad
 a=\lambda=\delta^{10},\qquad T=\log(1/\delta)\longrightarrow\infty .
\]
At $t=1/5$ in \eqref{qformula} the first two summands are
$O(\delta^4)$ and the third is $O(\delta)$. The point mass at
$x=3,y=v$ gives $F\le T+\log2$ for small $\delta$. In
\eqref{crosslower} the lower bound divided by $T$ tends to
$5(1-1/\sqrt2)>1$. Hence eventually $L_*>F$ and the collective
exponent is $T+O(1)$. The diagonal pair shares mass $1/2$, and
each cross pair has a large coordinate with squared overlap bounded
away from zero with $v$. Keeping these terms in the binary
coefficients bounds every binary rate.

Put $u=\min(t,1-t)$. The rays $e,v$ give the measured ceiling
$(1-u)T+O(1)$ by \lem{raybound}. For $t\le1/2$ take the same ray
$e$ under all three labels with weights $1/2,1/2,b_2$ in the
dominations. For $t\ge1/2$ take $v$ with weights $a,a,b_1$.
The identical ray law sums to one, giving ceiling $10uT+O(1)$.
The constants are uniform in the tilt, measurement and block size.
It follows that
\[
        \M\le\max_{0\le u\le1/2}\min\{1-u,10u\}T+O(1)
                      =\tfrac{10}{11}T+O(1).
\]
This is an additive separation along a family approaching the
rank boundary.
\end{proof}

\subsection{What already follows from binary testing}\label{binaryflag}

Strictness of the measured and reverse bounds for invertible
noncommuting binary states is already explicit in
\cite[Eqs.~(174)--(179)]{MNW}, see also \cite[Prop.~4.24]{HM}.
Even an unbounded additive loss with all pair rates bounded admits
a deduction from binary results if there is a common readable sector.
We give it to distinguish that mechanism from \sect{qutrit}.

Let $\sigma,\tau$ be qubits with common minor eigenvalue
$b=\delta^{10}$ and principal rays of squared overlap $\delta$,
$0<\delta<1/2$. Again write $T=\log(1/\delta)$. By symmetry and log convexity of the spectral
coefficient, its minimum occurs at the midpoint, with value
\[
 z=\Tr\sqrt{\sigma}\sqrt{\tau}
         =\delta+2(1-\delta)\sqrt{b(1-b)} .
\]
For a measured binary tilt write $u\le1/2$ for the smaller weight,
exchanging states if necessary. The principal rays and
\lem{raybound} bound the $k$th root of the coefficient below by
$(1-b)\delta^{1-u}$. Using the heavier state's principal ray in
both dominations bounds it below by $(1-b)^{1-u}b^u$.
The same maximization as above gives a per-copy ceiling
$(10/11)T-\log(1-b)$.

Put $r=1/3$, $h=2/3-b$ and use the full-rank states
\[
 \rho_1=r\sigma\oplus h\oplus b,\qquad
 \rho_2=r\sigma\oplus b\oplus h,\qquad
 \rho_3=r\tau\oplus r\oplus r .
\]
Each pair dominates a common operator of trace $r$ on one sector,
so its rate is at most $\log3$. Compressing a block POVM to the
all-qubit sector gives laws which, multiplied by $r^k$, lower bound
the full laws entrywise. The first two compressed laws coincide,
so the measured ceiling increases by at most $\log3$.

The collective value here equals
\begin{equation}\label{duplicated}
     -\log\min_{0\le s\le1}Z(s),\qquad
 Z(s)=r\Tr\sigma^s\tau^{1-s}+2(hb)^{s/2}r^{1-s}.
\end{equation}
Indeed read the sector word. If its weights under the labels are
$w_i$ and it has $m$ qubit sites, outcomes 1 and 2 can be merged
into the cheaper one because their conditional states coincide.
The remaining problem tests $\min(w_1,w_2)\sigma^{\otimes m}$
against $w_3\tau^{\otimes m}$. The binary trace inequality of
Audenaert et al.\ \cite[Thm.~1]{ACM} bounds its minimum sum cost
for positive matrices $A,B$ by $\Tr A^s B^{1-s}$. Since
$\min(w_1,w_2)^s\le(w_1w_2)^{s/2}$, summing over words gives
$p_n\le Z(s)^n$. Conversely \eqref{Wfloor} applies to
$\{1,2\}\mid\{3\}$. Formula~\eqref{F} reduces to
\eqref{duplicated} by averaging the first two weights under exchange
of the scalar sectors, using concavity. Thus the two bounds agree.
Every $Z(s)\ge rz$ and $Z(1/2)=r\delta(1+o(1))$.
Thus the collective rate is $T+\log3+o(1)$ and the additive gap
is at least $T/11-o(1)$ while $L_*\le\log3$ by the shared
scalar terms. Exactness in this example follows from the conditional
binary reduction even outside the sufficient region of \thm{two}.

\section{Binary comparisons with auxiliary states}\label{centers}

A binary comparison need not describe how the receiver measures
the actual samples. One can instead test whether proposed error
constraints are consistent after merging outcomes and transferring
the costs to two auxiliary states. We show that all such checks can
pass above the true rate at each of a prescribed finite set of block
lengths. We then show why this does not imply failure as the sizes
grow for a fixed input.

\subsection{Definition and necessity}

For a density matrix $S$ and $R\ge0$ set
\begin{align*}
 b_{i,n}(S,R)&=\max\big\{\Tr S^{\otimes n}M:
     0\le M\le I,\ \Tr\rho_i^{\otimes n}M\le e^{-nR}\big\},\\
 h_i(S,R)&=\liminf_n -n^{-1}\log b_{i,n}(S,R).
\end{align*}
This is the binary strong-converse transfer problem
\cite[Thm.~IV.10]{MO}. For a cut $A|B$ and centers $S,T$, require
a sequence of binary POVMs $(M,I-M)$ with lower exponents for
$\Tr S^{\otimes n}M$ and $\Tr T^{\otimes n}(I-M)$ at least
\begin{equation}\label{transfers}
                \min_{i\in A}h_i(S,R),\qquad
                \min_{j\in B}h_j(T,R),
\end{equation}
respectively. We include empty sides, requiring the effect on an
empty side to vanish and interpreting the empty minimum as infinity.
In this case the other side must have requirement zero. For a proper
cut, a zero requirement on either side allows assigning identity
to that side and zero to the other. Each
cut and pair of centers may use a different test. This freedom and
the separate costs differ from a common binary test of composite
hypotheses \cite{MSW,FMVW}.

At block size $k$ replace every $\rho_i$ by $\rho_i^{\otimes k}$,
allow arbitrary centers on $k$ copies including singular ones,
and replace $R$ by $kR$. Repetition is independent on the block
level. Say that $R$ \emph{passes at $k$} if all these requirements
hold.

\lead{Necessity at the lower exponent}
Every $0\le R\le E_-$ passes at each fixed $k$. To see the endpoint
issue, take an optimal joint POVM at length $nk$ and set
$u_n=\max\{1,e^{nkR}p_{nk}\}$. Then $\log u_n=o(n)$ for fixed $k$.
Each $M_i/u_n$ is a feasible transfer effect for its own label at
block rate $kR$. Writing $b^{(k)}$ for the quantity computed with
block states gives
\[
 \Tr S^{\otimes n}\sum_{i\in A}M_i
                 \le u_n\sum_{i\in A} b^{(k)}_{i,n}(S,kR).
\]
The same inequality holds on the other side. Finiteness of the
family gives both required lower exponents. The binary POVM uses
the original sums of effects. Only the comparison uses rescaling.
An upper exponent alone gives just a subsequence in this argument,
since the full-rank optimum along multiples of $k$ has the same
upper exponent per specimen by \sect{records}.

\lead{What a common center detects}
For a full-rank reference state $\rho_i$ and arbitrary $S$,
\begin{equation}\label{stricttransfer}
       h_i(S,R)>0\quad\Longleftrightarrow\quad D(S\|\rho_i)<R .
\end{equation}
We include the argument to clarify singular centers and equality.
First suppose $D(S\|\rho_i)>R$.
Let $P$ be a typical spectral projection for $S^{\otimes n}$
of rank at most $e^{n(H(S)+\eta)}$, and $Q$ the projection on
eigenvalues of $\rho_i^{\otimes n}$ at most
$e^{-n(-\Tr S\log\rho_i-\eta)}$. Both have $S^{\otimes n}$-probability
tending to one by the law of large numbers. The effect $QPQ$ has
this property too, since replacing $I$ by $Q$ on either side costs
at most $\sqrt{\Tr S^{\otimes n}(I-Q)}$ in expectation by
Cauchy--Schwarz. Its cost under $\rho_i$ is bounded by the rank
times the threshold. Choose $0<2\eta<D(S\|\rho_i)-R$. This proves
$h_i(S,R)=0$. Increasing $R$ by $u>0$ and scaling each feasible
effect by $e^{-nu}$ increases $h_i$ by at most $u$. Thus $h_i=0$
also at equality, including $R=0$ by the identity effect.

In the opposite direction use the binary strong converse
\cite{MO}. Here is a direct estimate. For $\alpha>1$ put
$\beta=(\alpha-1)/(2\alpha)$ and
$Z_\alpha=\Tr[(\rho_i^{-\beta}S\rho_i^{-\beta})^\alpha]$.
For a feasible effect the sandwiched R\'enyi data processing
inequality \cite[Thm.~1]{FL} for the two-outcome measurement gives
\[
 (\Tr S^{\otimes n}M)^\alpha
       \le Z_\alpha^n (\Tr\rho_i^{\otimes n}M)^{\alpha-1}.
\]
Indeed the input power trace is $Z_\alpha^n$. For output laws
$P,Q$ the sum $\sum_y P(y)^\alpha Q(y)^{1-\alpha}$ cannot exceed
this trace. Keep just the term for $M$ and multiply by
$Q(M)^{\alpha-1}$. The zero effect is immediate. At $\alpha=1$ the derivative of
$\log Z_\alpha$ is $\Tr S\log S-\Tr S\log\rho_i$. The power
derivative contributes the first term, and differentiating the two
outer factors gives the second by cyclicity and $\beta'(1)=1/2$.
The matrix inside the power has constant rank by invertibility of
the factors, so the positive spectrum stays separated from zero
locally. Consequently
\[
 h_i(S,R)\ge\frac{\alpha-1}{\alpha}
        \left(R-\frac{\log Z_\alpha}{\alpha-1}\right)>0
\]
for $\alpha$ sufficiently close to one when $D(S\|\rho_i)<R$.

For $S=T$ the two error probabilities sum to one. A cut can meet
both requirements exactly when at least one is zero. Thus testing
all common centers recovers precisely $R\le L_{A\cup B}(0)$
by \eqref{stricttransfer} and \eqref{lograd}. At size $k$ the
log-Euclidean radius scales by $k$ by the tensor log identity in
\eqref{lograd}, even though centers may be entangled. For two labels,
taking the two original states as separate centers forces both
exponents to be at least $R$, since $h_i(\rho_i,R)=R$ by the effect
$e^{-nR}I$. The binary Chernoff theorem and necessity therefore
give an exact test in that case.

\subsection{A single input at sizes one and one thousand}

Use \eqref{qfamily} with
\begin{equation}\label{sharp}
 a=0.02,\quad p=(0.4,0.4,0.2),\quad 0<\lambda\le e^{-10^{10}},
 \qquad R=F_0+0.01 .
\end{equation}
The third state will also be called label 3. Put
$C_i(q)=-\sum_x q_x\log a_i(x)$ for $i=1,2$. Directly from
$Z_0=0.1+0.8\sqrt{0.0096}$ we have
\[
 1.72<F_0<1.73,\qquad q_*(3)>0.55,\qquad
 q_*(1)=q_*(2)>0.21,\qquad C_1(p)=C_2(p)>1.99 .
\]

\begin{theorem}\label{centerthm}
The inputs \eqref{sharp} have $F_0-10^{-6}<E_-=E_+=F\le F_0$.
The rate $R$ passes at size one and fails at size $1000$.
For every preassigned integer $K\ge1$ there are inputs of this
same dimension and label count and a rate above $F_0$ passing
simultaneously at all sizes $1\le k\le K$. The noise and the excess
rate may depend on $K$.
\end{theorem}

\begin{proof}
\emph{Actual rate.}
For either $i=1,2$ the operator
$H=-(1-10^{-6})\log A_i-10^{-6}\log B$ has compression on $v$
above $1.98$ and on $v^\perp$ at least $10^4 I$. Its off-diagonal
norm is below $4$ since $\norm{\log A_i}<4$.
As $0.01(10^4-1.97)>16$, completing the square gives $H\ge1.97I$.
At least two eigenvalues are at least $10^4$ by the variational
principle. Hence $\Tr e^{-H}\le e^{-1.97}+2e^{-10000}<e^{-F_0}$.
Theorem~\ref{two} now gives equality at $F$. In \eqref{qformula},
$t=10^{-8}$ gives coefficient at most $50^t Z_0+2e^{-100}$
since $g_x\ge1/50$, proving the lower estimate.
The ceiling $F_0$ can also be seen directly. Project $v^{\otimes n}$
onto a type approaching $q_*$ and normalize. The squared overlap
has exponent $D(q_*\|p)$, while on this type the two diagonal costs
have exponents $C_i(q_*)$. On the original ray the third state has
weight $b_1^n$. Thus \eqref{charged} gives the ceiling
$D(q_*\|p)+\max_i C_i(q_*)=F_0$ by symmetry.

\lead{Rejection at size 1000}
On the cut $3\mid12$ take the center on the first side to be the
pole $v^{\otimes1000}$ as a pure state, and the other its normalized
projection on type $(220,220,560)$. The third state dominates its
center with weight $b_1^{1000}$. The other two dominate theirs with
the same smaller weight $c$, and the squared overlap is $w^2$, where
\[
 c=(0.02\cdot0.48)^{220}(0.5)^{560},\qquad
 w^2=\binom{1000}{220}\binom{780}{220}(0.4)^{440}(0.2)^{560}.
\]
For clarity, a sufficient rational comparison is
\begin{equation}\label{rationalcenter}
 cw^2>8(0.1784)^{1000}(2/5)^{10}>Z_0^{1000}e^{-10}.
\end{equation}
The first inequality follows by integer multiplication using
$\binom{1000}{220}\binom{780}{220}=1000!/(560!\,220!^2)$.
For instance grouping the powers gives the ratio of $cw^2$ to
$(0.1784)^{1000}(2/5)^{10}$ between $8.40$ and $8.41$.
The second uses $\sqrt{0.0096}<0.098$ and $e>5/2$.
By tensoring the dominations both required exponents per block
are at least $1000R+\log c>-\log w^2$. But after $m$ repetitions
the binary sum error is at least $(w^2)^m/2$ by \eqref{charged}.
This proves rejection.

\lead{Which cuts can constrain size one}
For any center $U$ write $J_U=-\log\ip v{Uv}$. If $J_U<10^{-4}$,
its trace distance $\norm{U-vv^*}_1/2$ is below $0.01$ by decomposing
$U$ into pure states, using the two-ray trace distance and concavity
of the square root. Its largest eigenvalue is at least
$e^{-J_U}$, so $H(U)\le H_2(10^{-4})+10^{-4}\log2<0.002$ by
maximizing the entropy of the remaining mass. Here
$H_2(t)=-t\log t-(1-t)\log(1-t)$.
The spectral range of $-\log A_i$ has length $\log25$.
Consequently
\[
 D(U\|A_i)>1.99-0.01\log25-0.002>R\quad(i=1,2).
\]
For $J_U\ge10^{-4}$,
$D(U\|B)\ge(1-e^{-10^{-4}})10^{10}-\log3>R$ by the weight on
$v^\perp$. A side containing 3 and either other label therefore
has zero requirement. This also settles the empty-side cuts. Up to exchange of the
sides only $3\mid12$ remains. Use $S$ on side 3
and $T$ on side 12 and write $J=J_T$.

\lead{Uniform control of the diagonal side}
We prove for $J<\infty$ that
\begin{equation}\label{transferbound}
                      \min_{i=1,2}h_i(T,R)\le0.995J .
\end{equation}
Put $w=Tv/\ip v{Tv}$ and $R'=R/0.995<F_0+0.02$. Cauchy--Schwarz
gives $T\ge e^{-J}ww^*$, with $v^*w=1$. For any law $q$ supported
on the nonzero entries of $w$, project $w^{\otimes n}$ onto an
approximating type on that support and normalize. Under $A_i$ this
ray costs $\exp(-nC_i(q)+o(n))$. Multiply its projector by the
minimum of one and the ratio of the allowed $e^{-nR'}$ to its
exact cost. By the multinomial estimate on the squared projection
norm and the domination by $T$, the negative normalized log of its
expectation under $T^{\otimes n}$ is at most
\[
        J+\sum_x q_x\log\frac{q_x}{|w_x|^2}+[R'-C_i(q)]_++o(1).
\]
The unnormalized weights $|w_x|^2$ are allowed by factoring out
their sum. Minimize over $q$, write the positive part as a maximum
of $t(R'-C_i(q))$ on $0\le t\le1$, and exchange by compact convex
minimax on this face. Normalizing the resulting weights gives
\begin{equation}\label{typeaux}
 h_i(T,R')\le J+\max_{0\le t\le1}
           \left[tR'-\log\sum_x |w_x|^2 a_i(x)^{-t}\right].
\end{equation}
In fact the estimate holds for the limsup, since the minimizing
type law can be rounded at every large length.

Choose \emph{one} $i$ before maximizing in $t$. Redefine
$q_x=|v_xw_x|/\sum_y|v_yw_y|$ and take the index with the larger
$C_i(q)$, so its $0.02$ coordinate has at least as much mass as its
$0.48$ coordinate. On positive coordinates put
$Y_x=q_x/(p_xa_i(x)^t)$ and
$J_i(t)=\log\E_qY-\E_q\log Y\ge0$. Since $\sum|v_xw_x|\ge1$,
\begin{align}
 \log\sum_x |w_x|^2 a_i(x)^{-t}-tF_0
 &\ge D(q\|p)+tC_i(q)+J_i(t)-tF_0\notag\\
 &\ge(1-t)D(q\|p)+tD(q\|q_*)+J_i(t). \label{jensen}
\end{align}
The last step uses the mean of $C_1(q),C_2(q)$ and the definition
of $q_*$. The right side is at least $0.02t$ uniformly, as follows.
\begin{itemize}
\item For $t\le1/2$ group the third coordinate against the others
in both divergences. Binary divergence is at least twice the squared
difference, by its second derivative $1/(x(1-x))\ge4$. Grouping
uses the log-sum inequality. Completing the square gives at least
$2t(1-t)(q_*(3)-0.2)^2\ge0.12t$.
\item For $t\ge1/2$ it suffices to consider $D(q\|q_*)<0.02$.
The same binary bound gives $q_1,q_2>0.11$. The ratio of the
two $Y$ values in the chosen order is at least $24^t$. Split off
mass $0.11$ from each to form an equal two-point sublaw. Concavity
of log bounds the full Jensen gap below by the mass times this
subgap, at least $0.22\log\cosh((\log24)/4)>0.06$.
\end{itemize}
Thus \eqref{typeaux} is at most $J$. Apply the constructed effects
on $\lceil0.995 n\rceil$ slots and identity on the others. They meet
the $e^{-nR}$ constraint, proving \eqref{transferbound} using the
all-length estimate.

\lead{The binary test}
For $J<10^{-4}$ charge the zero requirement on side 12. Otherwise
use as error effect on side 3 the event of at least $\lceil\tau n\rceil$
factors outside $v$, with $\tau=10^{-9}$. Its cost under $B$ is
at most $2^n\lambda^{\tau n}\le e^{-nR}$. Hence its probability under
$S^{\otimes n}$ meets the transfer requirement for every $S$ by
definition of the maximum. The complementary event has probability
under $T^{\otimes n}$ at most
$\exp(nH_2(\tau)-n(1-\tau)J)$, using the count of binary words
with at most $\tau n$ successes. This count is at most
$e^{nH_2(\tau)}$ by evaluating each such word under Bernoulli
parameter $\tau$. Since $\tau+10^4H_2(\tau)<0.005$, the exponent
is at least $0.995J$. For $J=\infty$ the complement has probability
zero. This proves passage at one.

\lead{Every preassigned finite bound}
Fix $K$. For each $k\le K$ use the word laws $p^{\otimes k}$,
$q_*^{\otimes k},a_i^{\otimes k}$ and pole $v_k=v^{\otimes k}$
in the proof of \eqref{typeaux}--\eqref{jensen}, selecting the
larger word cross entropy. Replace $F_0$ there by $kF_0$. There
is a $d_k>0$ for which the right side of \eqref{jensen} is at
least $td_k$. Up to half tilt use the third symbol in the first
position. For $1/2\le t\le1$ the sum
$tD(q\|q_*^{\otimes k})+J_i(t)$ is continuous on the closed simplex
for either label. Indeed $\E_q Y$ is a sum of squared masses over
positive denominators and $x\log x$ extends at zero. A zero would
force $q=q_*^{\otimes k}$, where the two constant words on 1 and 2
have equal positive mass and $Y$-ratio $24^{kt}$ in one order.
Strict Jensen excludes this. Take the smaller of the compact minima
and $0.12$.

Choose $R_K>F_0$ and $\eta\in(0,1)$ with
\[
 \frac{R_K}{1-\eta}<
     \min\left\{1.8,\ \min_{1\le k\le K}(F_0+d_k/k)\right\}.
\]
The fraction $1-\eta$ of blocks in the preceding argument gives
the diagonal-side ceiling $(1-\eta)J$ per block, with
$J=-\log\ip{v_k}{Tv_k}$. Near the pole, entropy is at most
$H_2(10^{-4})+10^{-4}k\log3$ and the cross-entropy loss at most
$0.01k\log25$, leaving both diagonal divergences above $1.8k$.
Outside the pole line every eigenvalue of $B^{\otimes k}$ is at
most $\lambda$, and the total mass there is at most $K\lambda$.
Choose $0<\tau<1/2$ with $\tau+10^4H_2(\tau)<\eta$, then choose
$\lambda$ in \eqref{sharp} small enough that
\[
 (1-e^{-10^{-4}})\log(1/\lambda)-K\log3>1.8K,\qquad
 \tau\log(1/(K\lambda))-\log2>1.8K .
\]
The first inequality gives the far-center divergence and the second
the cost of the same count test on blocks. All cuts therefore pass
at block rate $kR_K$ simultaneously through $K$, while the true
exponent is at most $F_0$.
\end{proof}

\subsection{What growing centers recover}

\begin{proposition}\label{grow}
For a covering two-group partition as in \thm{two}, passage at $k$
implies
\[
                 R\le\frac{-\log W_k+d^2\log(k+1)}{k}.
\]
When $F\le L_*$ the suprema of passing rates per specimen converge
to $F$, both for size $k$ alone and for all sizes through $k$.
\end{proposition}
\begin{proof}
Expand $W_k$ in the block bases of \sect{high}, combining multiplicity
coordinates as in \eqref{collective}. Among at most
$\sum_bD_b^2\le(k+1)^{d^2}$ terms one obeys
\[
       \min(c,d')|\ip xy|^2\ge W_k/(k+1)^{d^2},
\]
where $c,d'$ are the weighted side minima at two rows in one block
of multiplicity $m_b$. Use centers $xx^*\otimes I_{m_b}/m_b$ and
$yy^*\otimes I_{m_b}/m_b$ in that block, extended by zero. Every
side-$A$ state on $k$ copies dominates $c$ times the first center,
and every side-$B$ state dominates $d'$ times the second. A single
pure multiplicity coordinate could lose this scale.

The transfers thus require at least $kR+\log c$ and $kR+\log d'$
per block. For $m$ repetitions the common mixed factor can be
prepared freely on either hypothesis. The binary sum error is at
least $|\ip xy|^{2m}/2$ by the pure overlap argument. The smaller
of the two required rates is therefore at most $-\log|\ip xy|^2$,
proving the inequality. Since $-\log W_k/k\to F$, every fixed
$R>F$ eventually fails. In the exact region $F=E_-$ itself passes at every size. This proves
both limits.
\end{proof}

Outside the sufficient region this proof supplies only an upper
bound unless exactness is obtained separately. Neither a universal
bound on the necessary block size nor convergence of this comparison
to the arbitrary mixed-state exponent follows.

\clearpage
\section{What joint spectral information can be lost}\label{path}

The last obstruction concerned auxiliary tests that use the original
states. Here we ask what is lost by replacing the family itself by
summaries. The issue is the relative orientation of two directions,
each recoverable within a proper subfamily.

\begin{theorem}\label{loss}
For every $G>0$ there are two labelled quadruples $\mathsf A,\mathsf B$
of distinct full-rank states with
\[
                  E_-(\mathsf A)>E_+(\mathsf B)+G
\]
and identical data of both of the following kinds.
\begin{enumerate}[label=(\roman*)]
\item Each proper labelled subfamily up to simultaneous unitary
equivalence, with a separate unitary allowed for each subfamily.
\item The spectrum with multiplicities of every sum
$\sum_i f_i(\rho_i)$ for arbitrary real functions on the individual
spectra.
\end{enumerate}
Dimension eight suffices. One can also impose equality of all ordered
traces of products of at most any preassigned $\ell$ individual
spectral functions, allowing dimension to depend on $\ell$.
In either version one can simultaneously match all polynomial
vanishing tests on the entries and their conjugates over $\mathbb Q(\ii)$.
\end{theorem}

The second datum includes the entire log-Euclidean objective with
all offsets on all subsets. Thus even all the signs in
Lemma~\ref{transition} agree between the two families. It also fixes the spectra of
$\sum_i t_i\log(\rho_i^{\otimes n})$ for all real $t_i$, since this
is a sum of commuting copies of the one-site pencil. Ordered trace
invariants of sufficiently high dimension-dependent degree can
determine mixed tuples \cite[App.~D]{OBG}. Matrix coefficients in
pencil rank tests are also a stronger resource \cite{DKMV}.
These facts delimit the information excluded by \thm{loss}.

\subsection{Two matchings on a path}

Use vertices $1,\ldots,2k$. A link starting at $j$ with phase
$z$, $|z|=1$, carries the ray $(e_j+ze_{j+1})/\sqrt2$. A matching
projection sums these ray projectors over disjoint links and includes
the identity on unmatched vertices. Define $P_1,P_2$ on all odd
links with phase lists $\mathbf1,x$ respectively, and $P_3,P_4$
on even links with lists $\mathbf1,y$, including the two endpoints.
Their ranks $r_i$ are $k,k,k+1,k+1$. Use
\begin{equation}\label{noisy}
           \rho_i=(1-\epsilon)P_i/r_i+\epsilon I/(2k),
                    \qquad 0<\epsilon<1 .
\end{equation}
At $k=4$ the two lists in $\mathsf A$ are
\[
        x=(-1,\ii,-1,-\ii),\qquad y=(\ii,\ii,-\ii).
\]
In $\mathsf B$ change only $x$ to $x'_j=\overline{x_{k+1-j}}$,
giving $(\ii,-1,-\ii,-1)$.

A diagonal unitary adjusts the phase on each link independently,
multiplying all labels on that link by the same phase. Indeed one
can choose the vertex phases successively along a path. When one
odd label is omitted, adjust the remaining odd phases, leaving even
links unchanged. When one even label is omitted first reverse the
path, which conjugates and reverses the two odd lists, then adjust
the remaining even phases. This proves (i).

Every pencil in (ii) reduces to $cI+\sum_i t_iP_i$. Its diagonal
is unchanged by reversal, including the two equal endpoints.
Off-diagonal moduli are $|t_1+t_2x_j|/2$ on odd links and
$|t_3+t_4y_j|/2$ on even ones. The latter are constant because all
$y_j=\pm\ii$ and $t_i$ are real. After reversal the moduli agree
with those in $\mathsf B$. Diagonal rephasing matches every entry,
with free choices at zero links. The unitary can depend on the
coefficients. Polynomial identity extends characteristic polynomial
equality to complex coefficients, without a singular-value claim.
For the short example an ordered value already differs. Direct
multiplication gives
\[
     \Tr(P_1P_2P_3P_4)=
       \begin{cases}
         (10+4\ii)/16&\text{in }\mathsf A,\\
         (8+2\ii)/16&\text{in }\mathsf B .
       \end{cases}
\]

Write $S_{ij}$ for intersections of the \emph{top eigenspaces}
$\ran P_i,\ran P_j$. The noisy states themselves have full support.
Here $S_{12}=0$ as every $x_j\ne1$. Common even membership forces
zero on all interior vertices, and adding either odd label then
forces both endpoints to vanish. Thus all splits of the top ranges
pass except possibly $13\mid24$ and $14\mid23$. Each of their sides
is a line. Along the path successive component ratios are the
selected link phases. Starting with $1/\sqrt{2k}$, the two overlaps
are, up to conjugation,
\begin{equation}\label{pathsum}
           \frac1{2k}\sum_{j=1}^k(1+x_j)\prod_{h<j}x_h y_h^{\pm1}.
\end{equation}
Only $\ii,-\ii$ positions in $x$ contribute. For either sign the
second prefix divided by the first is $-\ii$ in $\mathsf A$ and
$+\ii$ in $\mathsf B$. After a common unit phase is removed the
numerators are $(1+\ii)\mp\ii(1-\ii)$, hence zero and $2+2\ii$.
The squared overlaps are zero and $2/k^2$ respectively.

\subsection{Matching any bounded length of ordered traces}

Given $\ell\ge1$ put $h=4\ell+6$, $k=5h$. In $\mathsf A$ put
$\ii,-\ii$ at odd-link indices $a=3h+1,b=4h+1$ and $-1$ elsewhere
in $x$. Take $y_j=\ii$ except for $y_c=-\ii$ at $c=3h+h/2$.
As before take conjugate reversal of $x$ in $\mathsf B$, giving
special indices $h,2h$. Without the even defect the prefix ratio
is $\ii(-1)^{h-1}(\ii^{\pm1})^h=\ii$ because $h\equiv2\bmod4$.
Only the interval in $\mathsf A$ contains the defect. We obtain
the same two squared overlaps as in \eqref{pathsum} and the same
proofs of (i) and (ii).

Expand an ordered trace into closed walks starting at all vertices.
Each spectral function is affine in its projection, so a factor
allows staying or moving by one edge. Subtract the corresponding
walk sum for the reference with all $x_j=-1$ and unchanged $y$.
A nonzero difference must touch a changed odd link. Each is more
than $\ell$ vertex steps from the other, the even defect and the
boundary. Translation by an even number of vertices pairs all walks
touching an indicated phase with walks touching the same phase in
the other example, preserving also the subtracted contribution.
This proves the bounded-length equality.

\subsection{Turning the two overlaps into a gap}

At $\epsilon=0$, \thm{state} gives a finite perfect block of some
length $m$ in $\mathsf A$. Fix this block before adding noise.
Repeat it $N=\lfloor n/m\rfloor$ times and exclude a most frequent
outcome. In the convex expansion of the noisy states a wrong block
requires at least one noise component, of probability at most
$m\epsilon$. The noise is never read. A final error requires at
least $N/4$ wrong blocks. Thus for $m\epsilon<1$,
$p_n(\mathsf A)\le4\,2^N(m\epsilon)^{N/4}$. In $\mathsf B$ use the
two lines of one failed split. Each state dominates its line
projector with weight at least $(1-\epsilon)/(k+1)$. Hence
\begin{equation}\label{pathbounds}
 \begin{aligned}
 E_-(\mathsf A)&\ge\frac{\log(1/(m\epsilon))}{4m}
                                  -\frac{\log2}{m},\\
 E_+(\mathsf B)&\le\log\frac{(k+1)k^2}{2(1-\epsilon)}
 \end{aligned}
\end{equation}
by \eqref{charged}. Taking sufficiently small rational $\epsilon$
gives any requested gap with strict slack. In fact the first lower
bound uses only repetitions of a fixed measurement and so holds
also for $\M(\mathsf A)$. This proof needs no
convergence of either normalized risk.

\subsection{A twelve-copy certificate for the short path}\label{twelve}

We give an explicit $m$ in \eqref{pathbounds} for $k=4$.
In the noiseless $\mathsf A$ let $V_1,V_2$ be isometries onto
$(\ran P_i)^{\otimes m}$ for the two odd labels, and put
$V=[V_1\ V_2]$, $Z=V_1^*V_2$, $Q_j=I-P_j^{\otimes m}$ for
$j=3,4$. In the two domains let $A_j,B_j$ be the inverse images
of $S_{1j}^{\otimes m},S_{2j}^{\otimes m}$. These are lines by
\eqref{productid}. Let $D_A$ project obliquely onto $A_3$ along
$A_4$, zero off their span, and define $D_B$ similarly. Put
\[
 Z_3=(I-D_A)^*Z(I-D_B),\qquad Z_4=Z-Z_3 .
\]
Then $Z_j B_j=0$ and $Z_j^*A_j=0$. For $j=4$ use that $Z_4$ acts
on $B_4$ as $D_A^*Z$ and $Z_4^*$ on $A_4$ as $D_B^*Z^*$.
Both restrictions vanish since the corners between $A_3,B_4$
and $A_4,B_3$ vanish by \eqref{pathsum}.

Write $c=1/\sqrt2$ and $g=\sin^2(\pi/8)$. On each odd link the
two ray overlaps have modulus at most $c$, so $\norm Z\le c^m$.
On either odd side the two lines have overlap modulus $2^{-m}$,
since the common odd phases cancel and
$\left|\sum_{j=1}^4\prod_{h<j}y_h\right|/4=1/2$.
On two unit lines of overlap modulus $z<1$ the complementary oblique
projection has norm $(1-z^2)^{-1/2}$, by resolving the second
line along and perpendicular to the first. Therefore
\[
       \norm{Z_3}+\norm{Z_4}
              \le c^m\left(1+\frac2{(1-2^{-m})^2}\right).
\]

For $G_j=V^*Q_j V$ the two diagonal blocks have gaps at least $g$
off $A_j,B_j$. Indeed for each separate odd and even pair one can
remove all phases. In normalized odd-pair coordinates the compressed
one-copy complementary form is
$\tfrac14\sum_{a=1}^3|u_a-u_{a+1}|^2$. The cosine modes
$\cos(\pi l(a-1/2)/4)$, $0\le l\le3$, give eigenvalues
$\sin^2(\pi l/8)$ by substitution. The retained projection compressed
to the odd space thus has one unit eigenvalue and the rest at most
$1-g$, also after tensoring.

The off-diagonal block of $G_j$ has norm at most $2c^m$.
For the term from $P_j$ rephase whole odd pairs to remove the
even phases, preserving both odd lists. Four times the one-copy
matrix of $P_j$ between the odd bases is
\[
 C=\begin{pmatrix}
 1&1&0&0\\ -1&1+\ii&1&0\\ 0&\ii&0&1\\ 0&0&-1&1-2\ii
 \end{pmatrix}.
\]
The leading minors of $8I-C^*C$ are $6,23,120,128$, giving
$\norm{C/4}\le c$. Tensoring and including $Z$ proves the bound.
The lines are killed by $Q_jV$ separately, so $G_j$ on the
complement of their direct sum dominates $a_m I$, $a_m=g-2c^m$.
For $m=12$ we have $a_m>0.115$ and
$2\sum_{j=3,4}\norm{Z_j}<0.094$.

With $s_j=\norm{Z_j}$ set
\[
 T_j=\begin{pmatrix}s_j\Pi_{A_j^\perp}&Z_j\\
 Z_j^*&s_j\Pi_{B_j^\perp}\end{pmatrix},
 \qquad M_j=Q_jV G_j^+ T_j G_j^+ V^*Q_j .
\]
The support constraints and Cauchy--Schwarz give $0\le T_j\le2s_j I$.
Thus $V^*M_jV=T_j$ and $\norm{M_j}\le2s_j/a_m$ since
$\norm{Q_j V G_j^+}^2=\norm{G_j^+}$. Now $F_b=I-M_3-M_4\ge0$
has $V_1^*F_b V_2=0$. With $D$ the orthogonal projection onto
$\ran(F_b^{1/2}V_1)$, choose
\[
 M_1=F_b^{1/2}(I-D)F_b^{1/2},\qquad M_2=F_b^{1/2}D F_b^{1/2}.
\]
These effects complete the POVM and kill the respective true
ranges. At $\epsilon=2^{-320}$ the bounds in \eqref{pathbounds}
are now above $4.51$ and below $3.69$, respectively.

\subsection{Matching algebraic zeros as well}

Fix the rational noise with strict slack. Write $a,b$ for the
two special odd indices of $\mathsf A$ and $a'=k+1-b,b'=k+1-a$
for the reversed ones. All four are distinct in both constructions.
In the field $\mathbb Q(\ii,\sqrt2)$ take the automorphism $\sigma$
fixing $\ii$ and negating $\sqrt2$. For rational $t$ close to
$1/\sqrt2$ put
\[
             u=(1+t\sqrt2)/2,\qquad z=(u+\ii)/(u-\ii).
\]
In $\mathsf A$ put $z,\bar z$ at $a,b$ and
$\sigma z,\overline{\sigma z}$ at $a',b'$, leaving all other
$x$ entries equal to $-1$. In $\mathsf B$ again conjugate-reverse
the list. The second tuple is now the entrywise $\sigma$-image of
the first, since the link projectors have rational normalization
$1/2$ and $\sigma$ commutes with conjugation. The unitary and
pencil proofs persist. In the long example all four neighborhoods
are mutually separated and far from the endpoints and even defect,
so the walk argument pairs four neighborhoods by phase.

Every polynomial over $\mathbb Q(\ii)$ in entries and their
conjugates vanishes simultaneously on the two tuples or on neither.
This includes minors, and rank and zero tests after field elimination
and Gram inversion on independent columns. In particular the
individual spectral projections are obtained over this field, with
identical rational eigenvalues for the states. No preservation of
order, arbitrary real coefficients or quantitative trace values is
implied.

Finally put $\Delta=|t-1/\sqrt2|$. The phase map on the real line
has derivative of modulus at most two. Each modified phase differs
from its respective original by at most $\sqrt2\Delta$ since $u$
tends to 1 and $\sigma u$ to zero. The projector change has norm
at most $\Delta/\sqrt2$ by the two-by-two link matrices on disjoint
edges. Thus state changes have norm at most $\Delta/(k\sqrt2)$.
Relative to the noise floor $\epsilon/(2k)$ the perturbed states
lie between $1-\eta$ and $1+\eta$ times their originals in positive
order, where
$\eta=\sqrt2\Delta/\epsilon<1$ for sufficiently small $\Delta$.
Tensoring and optimizing decreases the first lower bound by at most
$\log(1+\eta)$ and increases the second upper bound by at most
$-\log(1-\eta)$. The desired strict gap survives. The nonzero
corners of $\mathsf B$ remain nonzero by continuity, and hence so
do their field conjugates in the perturbed $\mathsf A$. Both
perturbed top-range experiments therefore fail perfect exclusion.
For the short numerical example
$t=2^{-340}\lfloor2^{340}/\sqrt2\rfloor$ gives $\eta<2^{-19}$.
Each prefix product changes by at most $4\sqrt2\Delta$, so the
nonzero overlaps and the displayed numerical margins survive.
This completes the proof of \thm{loss}.

\section{Revealed preparations and a growing matrix test}\label{threshold}

\subsection{Three symmetric qubits}

Take three qubits with eigenvalues $a=1-b,b$, $0<b<1/2$, whose
principal rays have Bloch polar angle $\theta\in[0,\pi/2]$ and
azimuths spaced by $2\pi/3$. Set
\[
 z=1-\tfrac34\sin^2\theta,\qquad
 f(t)=-\log\left(2\sqrt{ab}\cosh\left(\tfrac t2\log(a/b)\right)\right).
\]
Their common pairwise squared principal overlap is $z$. Each binary
coefficient minimizes at half tilt by symmetry and log convexity,
so the pair rate is $-\log(z+2(1-z)\sqrt{ab})$.
For a unit Bloch axis $u$ and vector of Pauli matrices $\mathbf P$,
the log state equals
$\frac12\log(ab)I+\frac12\log(a/b)u\cdot\mathbf P$ by its two
spectral projections. The length of a convex combination of the
axes is minimized at the midpoint on an edge and at the center on
the triangle. Indeed all axes have the same vertical component and
the horizontal components form a centered equilateral triangle.
The two minimum lengths are $\sqrt z$ and $\cos\theta$. Applying
\eqref{triple} and \eqref{lograd} gives
\[
                    f(\sqrt z)\le E_-\le E_+\le f(\cos\theta).
\]
At $b=0.01,\theta=\pi/6$ this is approximately $[0.22085,0.29934]$
with pair rate $0.16274$. At the equator the triple lower bound
grows as $\tfrac14\log(1/b)+O(1)$ while the pair rates remain
bounded. This alone does not show an advantage over classical
records. In fact the equatorial trine POVM consisting of $2/3$
times the three principal complements sums to identity by the
zero sum of the axes. Its laws are permutations of
$(2b/3,1/2-b/3,1/2-b/3)$. Equal tilt weights already yield
$\tfrac13\log(1/b)+O(1)$ by \eqref{measured}.

\subsection{The effect of revealing a pure refinement}

In contrast with a measurement producing classical records, a
preparation flag supplies extra information. Fix $k$, refine each
$\rho_i^{\otimes k}$ into a finite ensemble of pure rays with a common
flag alphabet and reveal the flag as in \eqref{flagmodel}. Forgetting
the flag must recover the original state. Repeat the refined block
independently, allowing joint measurements. We show that even
optimizing these upper bounds over $k$ can miss the true exponent.

On a face of finite single-exclusion cost in \thm{flagthm}, all
three labels must survive in at most two groups, so some pair
$i,j$ agrees in ray throughout that face. If $p_i$ are the block
flag laws, averaging the two divergences and normalizing their
geometric weights gives
\begin{equation}\label{geometric}
 \max_l D(q\|p_l)\ge -\log\sum_{x\in F}\sqrt{p_i(x)p_j(x)}
                       \ge -k\log\Tr(\rho_i\#\rho_j).
\end{equation}
The second bound is a reverse-test fidelity comparison
\cite[Thm.~2]{Mat}. To prove it, let $A=\rho_i^{\otimes k}$,
$B=\rho_j^{\otimes k}$ and $X$ be the sum of the common ray
projectors weighted by $\sqrt{p_i(x)p_j(x)}$ on the face.
The block matrix with diagonals $A,B$ and off-diagonals $X,X$
is positive by summing the common rank-one contributions and unused
diagonal mass. The Schur complement gives $XA^{-1}X\le B$. Conjugate
by $A^{-1/2}$, use $X\ge0$ and take positive square roots to get
\[
 X\le A\#B=A^{1/2}(A^{-1/2}BA^{-1/2})^{1/2}A^{1/2}.
\]
Square-root monotonicity follows by integrating the order-preserving
$T(T+sI)^{-1}$ against $ds/(\pi\sqrt s)$ on $s>0$. The mean respects
tensor products by the formula, proving \eqref{geometric}.

For our qubits the middle matrix for one copy has determinant one.
Cayley--Hamilton gives $T^{1/2}=(I+T)/\sqrt{2+\Tr T}$ there, so
\[
 \Tr(\rho_i\#\rho_j)
 =\frac{2}{\sqrt{2+\Tr(\rho_i^{-1}\rho_j)}},\qquad
 \Tr(\rho_i^{-1}\rho_j)=2z+(1-z)(a/b+b/a).
\]
At $b=0.01,\theta=\pi/6$ every such revealed rate per specimen
exceeds $0.856$. Even the north pole as trial state in
\eqref{lograd} gives actual upper rate
$-(1-m)\log a-m\log b<0.318$ with $m=(1-\cos\theta)/2$.
For fixed positive $\theta$ the revealed lower bound grows as
$\tfrac12\log(1/b)-O(1)$. The comparison is uniform in $k$ after
independent repetition of each fixed refinement. There is no
exchange of the two limits.

The same obstruction applies to finite classical preparation tests
that use label-independent states given the classical index. Split
each prepared state into pure rays by a label-independent conditional
randomization. Retaining both indices preserves the classical
coefficient, since the common conditional probabilities sum to one.
Conditioned on the two indices the ray is common, so this is a
special case of the revealed experiment. Also, if one tries to
lower bound actual error with a pair of directions of common weight
$t$ on two sides as in \eqref{charged}, one side contains a pair of
labels. On that side apply the block comparison with $X=t\,vv^*$
for its common direction. It gives $t\le(\Tr(\rho_i\#\rho_j))^n$.
Even subexponentially many prices $t|\ip vw|^2$ of this form cannot
reach the error scale in this example.

\subsection{A threshold using Hermitian directions}

There is an exact lower-exponent test with growing matrix sizes.
Use the weighted blocks $R_{i,b}$ of \sect{high}. For $t=e^{-nR}$
put $K_{i,b}=(I+R_{i,b}/t)^{-1}$, unrelated to channel spans.
Define
\[
 m_n(R)=\min_b\ \inf_{Y=Y^*,\ \Tr Y=1}
           \sum_i\Tr\left[(K_{i,b}^{1/2}Y K_{i,b}^{1/2})_+\right]
\]
where the positive part is taken before the trace.

\begin{proposition}\label{dual}
For full-rank single exclusion,
\[
              E_-=\sup\{R\ge0:\liminf_n m_n(R)>0\}.
\]
\end{proposition}
\begin{proof}
In a block the least $c$ allowing $\sum_i M_i=I$ with
$0\le M_i\le cK_i$ is the reciprocal of its indicated infimum.
Indeed the compact convex sum of intervals $[0,K_i]$ has support
function the displayed sum of traces, by writing its variables as
$K_i^{1/2}T_iK_i^{1/2}$ for $0\le T_i\le I$ and diagonalizing.
A strict separator of identity from a scaled sum has positive trace
since the sum contains zero. Normalize it to trace one. This proves
the reciprocal formula by separation without assuming attainment
on the unbounded space of directions.

If $p_n\le t$, twirl an optimum. In each block $\Tr M_iR_i\le t$
and $M_i\le I$, so $M_i^{1/2}(I+R_i/t)M_i^{1/2}\le2I$.
Taking the norm of $(I+R_i/t)^{1/2}M_i^{1/2}$ in the opposite
order gives $M_i\le2K_i$, also for singular effects. Conversely
$M_i\le cK_i$ costs at most $ctD_b$ per label in that block
since $R_iK_i\le tI$. A uniform $c$ therefore costs only a
polynomial times $t$. Every strict subrate of $E_-$ eventually
has $p_n\le t$, and $R=0$ works since $p_n\le1$. A positive
liminf in the test yields the uniform bound for all large $n$,
proving the supremum formula.
\end{proof}

\lead{Why positive directions do not suffice}
Take qubits $\rho_1,\rho_2$ of minor eigenvalue $\epsilon=e^{-20}$
with principal rays $\ket0,\ket+=(\ket0+\ket1)/\sqrt2$ and put
$\rho_3=0.99\rho_1+0.01\rho_2$. Merging outcome 3 into 1 and using
$\rho_3^{\otimes n}\ge0.99^n\rho_1^{\otimes n}$ bounds $p_n$ below
by $0.99^n$ times the binary optimum. The top rays then give
\[
                p_n\ge\tfrac12(0.99(1-\epsilon)/2)^n,
                 \qquad E_+<0.704 .
\]
At $R=1$ let $N_i$ count minor eigenfactors on $n$ sites and
$Q_i=\mathbf1_{\{N_i\ge n/10\}}$ for $i=1,2$. In this spectral
space $\rho_i^{\otimes n}\le e^{-2n}I$. Since $m_b\le2^n$ and
each $Q_i$ commutes with its state, $K_i\ge Q_i/2$ in every block.
The local minor projections have sum of least eigenvalue
$1-1/\sqrt2$. As $N_i/n\le0.1 I+Q_i$, this gives
\[
              K_1+K_2\ge\tfrac12(1-1/\sqrt2-0.2)I .
\]
For positive trace-one $Y$ the objective is just
$\Tr(Y\sum_iK_i)>0.046$. Restricting the directions to positive
matrices would therefore accept rate one.

\clearpage
\section{Boundaries of the results}\label{end}

For a fixed list the orthogonalities can be provided in different
coordinates, then made simultaneous by the exact positive completion
\eqref{telescope}. This determines positivity and the product rule.
Finding the capacity value or the least successful length in general
requires additional information. For devices the causal completion
has a different requirement, since it must preserve the remaining
memory on a continuing branch. No parallel-only classification for
many labels, control with noise, indefinite causal order or device
memory is covered here.

At finite state exponents, the overlap bound \eqref{small} permits a
single positive decomposition when the retained rows of different
groups are sufficiently separated. The biased qubit example rules
out extrapolating \eqref{collective} at rate $F$ without that
control, even with a subexponential loss in place of a polynomial.
The center examples and matching path data illustrate two different
ways that separate comparisons can miss a joint decision constraint.
They leave open formulas using other joint information.

In particular Proposition~\ref{dual} still involves growing matrices.
An evaluation from fixed-size data would require uniform control of
the Hermitian-direction infima across blocks below the proposed
threshold and a vanishing subsequence above it, or another way to
determine the rate. The general fixed-variable question
\cite{MNW,JMMW,Zoo} and convergence of the arbitrary mixed-state
normalized log error remain open here.

\section*{AI disclosure}
\phantomsection\addcontentsline{toc}{section}{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}